\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,longtable,graphicx,xcolor}
\usepackage{float}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\usepackage{listings}
\lstdefinestyle{lean}{basicstyle=\ttfamily\fontsize{6.6}{8.2}\selectfont, breaklines=true, breakatwhitespace=true, breakindent=2em, columns=fullflexible, keepspaces=true, frame=single, rulecolor=\color{black!30},
  aboveskip=5pt, belowskip=5pt, literate={κ}{{$\kappa$}}1 {θ}{{$\theta$}}1 {·}{{$\cdot$}}1 {δ}{{$\delta$}}1 {×}{{$\times$}}1 {…}{{\ldots}}1 {ℕ}{{$\mathbb{N}$}}1 {ℚ}{{$\mathbb{Q}$}}1 {ℤ}{{$\mathbb{Z}$}}1 {→}{{$\to$}}1 {∀}{{$\forall$}}1 {∃}{{$\exists$}}1 {∈}{{$\in$}}1 {∉}{{$\notin$}}1 {∑}{{$\sum$}}1
  {√}{{$\surd$}}1 {∧}{{$\land$}}1 {∨}{{$\lor$}}1 {≠}{{$\ne$}}1 {≤}{{$\le$}}1 {⟨}{{$\langle$}}1 {⟩}{{$\rangle$}}1 {¬}{{$\lnot$}}1 {σ}{{$\sigma$}}1 {↔}{{$\leftrightarrow$}}1}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\makeatletter\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{2ex \@plus .7ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}\makeatother
\newtheorem{theorem}{Theorem}
\newcommand{\op}[1]{\textsf{#1}}
\newcommand{\nWeights}{1,046,109}

\newcommand{\nWeightsConst}{1,760}
\newcommand{\nHeads}{103}

\newcommand{\nUnits}{45,070}
\newcommand{\nUnitsNamed}{42,114}
\newcommand{\nValues}{2,918}
\newcommand{\nColumns}{1,408}
\newcommand{\nWidth}{3,968}
\newcommand{\nRows}{478,656}
\newcommand{\nMachineTokens}{230,324}

\newcommand{\nPrograms}{601}
\newcommand{\nPositions}{196,022}
\newcommand{\nCompared}{3,035,988,736}

\newcommand{\nOpened}{42,804}
\newcommand{\nNeverOpen}{2,266}
\newcommand{\nKinds}{52}
\newcommand{\nAuthorInstr}{18 million}
\newcommand{\nAuthorPositions}{230,000}
\newcommand{\nTail}{3,520,374,176}

\newcommand{\nSailLines}{65,977}
\newcommand{\nLoader}{2,535}
\newcommand{\nLeanLines}{62,000}
\newcommand{\nNetStream}{8,425,472}
\newcommand{\nNetStates}{25,690,112}
\newcommand{\nOwnStates}{11,324,620,800}
\newcommand{\nRowsOther}{478,655}
\newcommand{\nFarUnits}{9,603}
\newcommand{\nDefs}{488}
\newcommand{\nDefLines}{1,791}

\newcommand{\nChunkPositions}{12,983}
\newcommand{\nChunkWrong}{4,660}
\newcommand{\nCheckerTokens}{115,159}
\newcommand{\nCheckerPrograms}{913}

\newcommand{\nProcessors}{nine}

\newcommand{\nRanges}{2,954}
\hypersetup{pdftitle={The computer inside a language model, proven correct},pdfauthor={Tejasvi Singh Tomar},pdfkeywords={language models, compiled weights, RISC-V, formal verification, Lean, Sail, linear attention, processor}}
\title{The computer inside a language model, proven correct}
\author{Tejasvi Singh Tomar\\[2pt] \normalsize ORCID \href{https://orcid.org/0000-0003-4668-3639}{0000-0003-4668-3639}}
\date{1 January 2027}
\usepackage{array}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\begin{document}
\maketitle
\begin{abstract}
The public language model Qwenputer carries a computer in its weights: eleven computed layers in front of Qwen3.5-4B are a RISC-V processor, and a chat program shows what it prints. We prove when its answers can be relied on. With a small adding program of ours, whoever uses this chat reads from the processor the right sum, or \texttt{error} if the call is no plain sum, in every complete answer to a call of at most 80 tokens. With few exceptions, two things hold for every program of 32-bit integer instructions (RV32IM). Over any number of steps, the processor's tokens are exactly the steps of the official RISC-V specification. And whatever the language model writes, the chat shows exactly what the program prints when this specification runs it on what the processor keeps of each call. The model's own calculator uses added instructions and is not covered. Checked by the proof assistant Lean, the theorems are about the published numbers and code, rounding included. They assume that PyTorch works in 32 bits inside each operation, rounds single operations as IEEE~754 asks, and has the right values of five functions. A library can spoil this: on one ARM server chip PyTorch 2.9.1 stores partial sums in 16 bits, and the model computes $15\cdot15=226$. To our knowledge, these are the first machine-checked proofs that a processor in the weights of a published language model follows its official specification, and that the sums read from it are right.
\end{abstract}
\section{Introduction}\label{sec:introduction}

Ask a language model for the sum of two long numbers, and the answer may be wrong. The public model Qwenputer, made by Divyansh Agrawal \citep{agrawal2026qwenputermodel,agrawal2026qwenputer}, does not have to guess. It is Qwen3.5-4B with eleven added layers whose weights were computed by a compiler, not trained. These layers are a 32-bit processor. The language model calls it like a tool, by writing a text between two tags. The processor then runs a program on this text, one short record of tokens for each instruction, and prints the result into the chat. The result consists of tokens that the model itself writes. Can one rely on it?

We prove when one can. The simplest case is this: \emph{with a small adding program of ours loaded, whoever uses Agrawal's chat program reads from the processor the right sum, or the word \texttt{error} if the call is no plain sum}. A plain sum is a row of whole numbers with plus signs between them. This holds for everything that the language model may write around the numbers. Two limits matter in practice. The call may have at most 80 tokens, which is room for two numbers with 57 digits in all, more than $10^{58}$ pairs; a longer call loses tokens, and then the answer can be a wrong number without a warning. And the answer must be complete, which its closing mark shows: the chat program stops after 60,000 tokens of the processor, three times what the sum of two numbers can need, and after 600 tokens of text, unless the user asks for more. Behind this simplest case stand two theorems that hold for all programs: one about the processor and one about the chat.

\paragraph{Why testing cannot settle it.} The author of the model tested it far beyond what is usual: official test programs, about \nAuthorInstr{} instructions in free runs of the compiled processor, and about \nAuthorPositions{} output positions of the finished model, without an error \citep{agrawal2026qwenputer,agrawal2026qwenputermodel}. But an addition of two 32-bit numbers has $2^{64}$ different inputs, and all these tests together touch fewer than one in a trillion of them. Processor designers know this problem, and prove their designs against a formal specification \citep{ploix2025comprehensive,cao2026theoremv}. A program written into weights is a design too. It can be proven correct for all inputs, although the model around it can only be tested.

\paragraph{What we prove.} Three theorems, in Lean \citep{moura2021lean}, a system whose small core, the kernel, checks every step.
\begin{itemize}\setlength{\itemsep}{2pt}
\item \emph{The processor} (Theorem~\ref{thm:main}). For any program of the covered instructions (Section~\ref{sec:domain}), any memory, any registers and any number of steps, the tokens that the whole model chooses are the records of the steps that the official RISC-V model takes. This official model is the formal specification kept by RISC-V International \citep{sailriscv}, translated into Lean by its own compiler. Faults are included.
\item \emph{The chat} (Theorem~\ref{thm:chat}). In the author's own chat program, with any program of these instructions, the user reads the words of the language model, whatever they are (only the first must not close a call), and at the end of each tool call, character by character, what the program prints when the official RISC-V model runs it on what the processor keeps of the call, the first 16 bytes of each of up to 80 tokens. The calculator that comes with the model uses six instructions that the author added to the standard. It is covered when its source is compiled without them: then it runs as RISC-V says, as long as the processor reports no fault, but that it calculates correctly is not proven.
\item \emph{An answer} (Theorem~\ref{thm:sum}). For the adding program the printed answer itself is proven to be right. For a second program, which computes a hash function, the result is proven to be right, too; it stands in the tokens of the processor, which the chat does not show.
\end{itemize}

\paragraph{What the proof assumes.} The numbers in these layers have 16 bits, and nearly every operation may round. The layer code is part of the public transformers library. It leaves the arithmetic to PyTorch, and PyTorch leaves much of it to routines made for the chip, which add the products of a row in different orders and round at different places. The theorems leave this open. They assume that the library works with numbers of 32 bits inside each operation, with the file loaded in its own 16-bit format, that it rounds single results to the nearest number as the standard IEEE~754 asks, and that five functions, such as an exponential, have the right values where they matter (Table~\ref{tab:rules}). Everything else about rounding is proven. For sums no test can be complete; we compared the assumption with what is documented or measured for \nProcessors{} kinds of chips, and looked for results that it forbids. Some things are compared or read, not proven (Section~\ref{sec:limits}): that the loading software writes the state that the theorems ask for, that the tokenizer shows each token as it should, and that our text in Lean says what the layer code, in version 5.27.1, and the chat program do.

\paragraph{What we found.} The processor gives no wrong result for any covered program, on any machine that does what Table~\ref{tab:rules} says. But a library can break it. On one ARM server chip PyTorch 2.6 to 2.11 stored partial sums in 16 bits, and with version 2.9.1 the published model computes $15\cdot15=226$ there (Section~\ref{sec:elsewhere}). On NVIDIA cards PyTorch allows the same by default; the author's software switches this off, and everybody who runs the file should. Version 0.6.2 of a library that speeds up these layers rounds once too often when it reads many tokens at once, and the processor then goes wrong. And for the covered instructions one fault is missing: a program that runs past the last word of the code memory goes on at the first one, where the specification asks for a fault. No correct program does this.

\paragraph{What remains open.} The result is not that language models can be proven correct. A \emph{program} inside a language model can be, like a compiler or a chip, up to the text on the screen. Four things remain for the language model: to call the processor when it should, to copy the numbers of a question correctly into the call, to repeat the answer as it is, and not to make up a call and an answer of its own, which would look the same on the screen. In one of our chats the processor printed a sum of 28 digits, which was right, and the next sentence of the language model repeated it with 25 digits.

To our knowledge, these are the first machine-checked proofs that a processor held in the weights of a published language model executes its instruction set as the official specification says, and that the sums which a user reads from it are right. The nearest earlier result is Norton's proof in Rocq that a network of threshold units, made for the purpose, executes a computer with a single instruction \citep{norton2026universal}; earlier processors in the weights of language models were tested, not proven (Section~\ref{sec:related}). A separate AI agent that had no part in the proof checked the statements, built everything again and made tests of its own. It is of the same kind as the AI tools that helped with the proof, and nobody from outside has checked the definitions so far. The proof, all programs and all results are public (Appendix~\ref{app:material}).
\section{The processor in the weights}\label{sec:processor}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize,>=Latex,
  st/.style={draw=blue!55!black,thick,fill=blue!7,rounded corners=2pt,align=left,text width=2.62cm,inner sep=3.5pt,anchor=north west,minimum height=3.3cm,execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\raggedright}},
  lg/.style={st,draw=orange!75!black,fill=orange!9},
  ot/.style={st,draw=black!60,fill=black!4},
  ar/.style={->,thick,black!65}]
\def\w{3.17}\def\h{-4.15}
\node[st] (a) at (0*\w,0) {\textbf{Where am I?}\\ layers 1, 2\\[2pt] The state holds the program counter.\\[2pt] \emph{Proven:} for any number of tokens};
\node[st] (b) at (1*\w,0) {\textbf{Fetch, unpack}\\ layers 3, 4\\[2pt] \texttt{lw x5, 8(x6)}\\[2pt] \emph{Proven:} the right instruction at every address of every program};
\node[st] (c) at (2*\w,0) {\textbf{Read registers}\\ layer 5\\[2pt] \texttt{x6} holds 1024\\[2pt] \emph{Proven:} one row is read, one is written, all others stay};
\node[lg] (d) at (3*\w,0) {\textbf{Compute}\\ layers 5, 6\\[2pt] $1024+8=1032$\\[2pt] \emph{Proven:} for every pair of 32-bit numbers};
\node[st] (e) at (4*\w,0) {\textbf{Read memory}\\ layers 7, 8\\[2pt] the word at 1032 is 42\\[2pt] \emph{Proven:} for every address and every content};
\node[ot] (i) at (0*\w,\h) {\textbf{Pick the token}\\ output head\\[2pt] ``last piece, 42''\\[2pt] \emph{Proven:} strictly the greatest score of 478,656 rows};
\node[ot] (h) at (1*\w,\h) {\textbf{Original model}\\ layers 12 to 43\\[2pt] switched off here\\[2pt] \emph{Proven:} adds exactly 0, whatever it has stored};
\node[lg] (g) at (2*\w,\h) {\textbf{Spell the token}\\ layer 11\\[2pt] 21 bits of its code\\[2pt] \emph{Proven:} one case of 61 applies at every place of every record};
\node[lg] (f) at (3*\w,\h) {\textbf{Pick the result}\\ layer 10\\[2pt] the loaded word, no fault\\[2pt] \emph{Proven:} one source applies, faults included};
\node[lg] (u) at (4*\w,\h) {\textbf{Other units}\\ layers 5 to 10\\[2pt] shift, compare, multiply, divide\\[2pt] \emph{Proven:} for every pair of 32-bit numbers};
\draw[ar] (a) -- (b); \draw[ar] (b) -- (c); \draw[ar] (c) -- (d); \draw[ar] (d) -- (e);
\draw[ar] (e) -- (u); \draw[ar] (u) -- (f); \draw[ar] (f) -- (g); \draw[ar] (g) -- (h); \draw[ar] (h) -- (i);
\draw[ar,rounded corners=4pt] (i.north) -- ++(0,0.45) -| node[pos=0.24,above,font=\scriptsize\itshape,inner sep=1.5pt] {the next token writes 42 into x5} (c.south);
\end{tikzpicture}
\caption{One instruction on its way through the model, and the part of the proof that covers each piece. The example loads the word at address $1024+8$ into register \texttt{x5}. Blue boxes read or write the recurrent state, orange boxes compute, grey boxes belong to the original model.}
\label{fig:path}
\end{figure}

The design is that of \citet{agrawal2026qwenputer}; we describe it as far as the theorems need it (Figure~\ref{fig:path}).

\paragraph{How it is used.} Ordinary software splits each instruction word of a program into its operation, its registers and its constant, and writes this packed form, with the data, into the model's recurrent state, the numbers that its layers carry from token to token. The language model calls the processor by writing a text between two tags. The processor keeps this text in a buffer: the first 16 bytes of each of its first 79 tokens and of the last one. Behind the closing tag the model chooses a start token, and the program runs.

\paragraph{Records of tokens.} The model has \nMachineTokens{} extra tokens, and for each instruction it writes a \emph{record} of them. For the instructions \op{addi}~$x_5,x_0,15$ and \op{mul}~$x_7,x_5,x_5$ it writes two tokens, one that says 15 and one that says 225. Large results take up to three tokens, and a division first writes its quotient digit by digit. Stores, taken branches and faults have records of their own, and after 63 instructions without a jump one extra token repeats the program counter. The last token of a record is what changes registers and memory. The system call with the number 1 prints a character, the one with the number 93 ends the run.

\paragraph{Memory in the recurrent state.} From layer to layer goes a vector of \nWidth{} numbers, the \emph{stream}: 2,560 \emph{columns} belong to the original model and \nColumns{} to the processor. Qwen3.5 uses gated DeltaNet layers \citep{yang2025gated}. Such a layer keeps, for each of its heads, a table of 128 rows and 128 columns. These tables are the recurrent state. A \emph{key} chooses rows to overwrite and a \emph{query} rows to read, a write gate says whether anything is written, and a decay number what happens to the rows that are not chosen. In front stands a small convolution, which can add the numbers of the three positions before. The computed weights make keys that are zero except in one place, so that one token overwrites one row and reads one row or the sum of two, and the table works as a memory. \nHeads{} heads hold the 31 registers, 32~KB of working memory, 128~KB of read-only data, 256~KB of code, the text buffer, the program counter, and a few counters, flags and digits. The program counter has two parts: the address that the last jump or extra token gave, and the number $n$ of instructions since then, at most 63, as the number $2^{-n}$ (times 128), which is halved with every instruction.

\paragraph{Logic in the feed-forward parts.} The second half of each layer is a list of units. A unit multiplies one weighted sum of its inputs by the positive part of another. With inputs that are 0 or 1, a unit can say ``all of these are 1'', and a few units together can add four-bit digits with a carry or compare numbers. \nUnits{} units unpack the instruction, compute all candidate results and choose the next token. In 62 columns of the stream stands the constant $2^{40}$. It dominates the size of the vector, so that the norm in front of each part divides all other columns by a known power of two.

\paragraph{The original model behind it.} The 32 original layers follow. At a token of the processor one column of the stream switches them off. The output head reads 21 \emph{code columns}, which spell the next token.
\section{What is proven}\label{sec:theorem}

\subsection{The processor}

The records of a run are defined in Lean by a small abstract processor with a program counter, 31 registers and a memory. The proof ties it to the official model on one side and to the language model on the other.

\begin{theorem}\label{thm:main}
Let the published file be computed token by token, by a library that does what Table~\ref{tab:rules} says. Let the official RISC-V model be in machine mode with the settings of Appendix~\ref{app:instructions}, in any state in which its program counter lies in the code memory, and let the recurrent state of the language model hold the same program counter, the same registers, the same memory and the program in its packed form, with the three conditions that Appendix~\ref{app:instructions} lists under ``The start''. Give the language model the start token, and let each next token be the one with the greatest score, or be drawn from the scores at any temperature from $2^{-16}$ to 60.

If the official model takes $k$ steps, all of them covered (Section~\ref{sec:domain}), then the tokens after the start token are exactly the records of these steps, one after the other, as many of them as have been computed. After each step that is followed by another one, the recurrent state holds the registers and the memory of the official model, bit for bit, and its program counter in the form of Section~\ref{sec:processor}, where $2^{-n}$ may be off by $n$ parts in $2^{19}$, too little to change what is read from it. If the next step is a fault or a jump out of the code memory, and covered too, the tokens go on with a fault record: its cause, the address of the instruction, and the end token. If it is the system call that ends a program, they go on with the end token. In both cases the extra token of Section~\ref{sec:processor} comes first if it is due.
\end{theorem}

The theorem is about the tokens of one run, up to its end token, computed one at a time, as when the model writes. The number $k$ is arbitrary. Drawing at random changes nothing, because a second theorem says by how much the right token leads: whenever the processor's columns spell a token, its score is at least 8{,}192 greater than each of the \nRowsOther{} others, whatever finite numbers the 32 original layers read from their own states. At temperature 60 every other token then has a probability of exactly 0 in 32 bits.

\subsection{The chat}\label{sec:chat}

The same file can be run in two ways. In Theorem~\ref{thm:main} the whole model computes every token. The author's chat program saves time. It computes the eleven layers at every token, either with the library's own code or, by default on a graphics card, with a copy of them that leaves out most of the zeros. Then it looks at the 21 code columns. If they name a token, this token comes next, and at the tokens of the processor the 32 original layers are not computed at all. If all 21 are 0, the original layers choose a token of the ordinary text, which we call a \emph{word}. From here on ``the language model'' means the part that writes the words.

So the text has two authors (Figure~\ref{fig:chat}), the language model and the processor. The processor writes the characters that the program prints and, when a run has ended, a new line, which the program has not printed. For the official RISC-V model a system call is an exception, and the environment decides what follows. Our environment does what the processor does in the chat. At the system call 1 the character in register \texttt{a0} is printed, and the model goes on behind the call. After any other stop a new line is printed, and the next run will begin at the next instruction. A printed character is an ordinary token of the text, which the language model reads like any other. A call begins with one special token and ends with another.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
  who/.style={font=\footnotesize\bfseries,align=right,text width=2.5cm,anchor=north east},
  txt/.style={font=\footnotesize\ttfamily,align=left,text width=6.2cm,anchor=north west,inner sep=3pt,rounded corners=2pt,draw=gray!50},
  why/.style={font=\footnotesize,align=left,text width=5.6cm,anchor=north west}]
\node[who] at (0,0) {question};
\node[txt] at (0.25,0) {Use calc: what is 17 + 25?};
\node[why] at (7.0,0) {of the user};
\node[who] at (0,-0.85) {language model};
\node[txt] at (0.25,-0.85) {<tool\_call>\\<function=calc>\\<parameter=expression>\\17 + 25\\</parameter>\\</function>\\</tool\_call>};
\node[why] at (7.0,-0.85) {any words; only the first must not close a call};
\node[who] at (0,-4.15) {processor};
\node[txt,draw=blue!55!black,fill=blue!7] at (0.25,-4.15) {<tool\_response>\\42\\</tool\_response>\\<think>\\[\baselineskip]</think>};
\node[why] at (7.0,-4.15) {\emph{proven}: character by character what the program prints when the official \mbox{RISC-V} model runs it on what the processor keeps of the call. (The program prints the marks around the answer, too)};
\node[who] at (0,-7.3) {processor};
\node[txt,draw=blue!55!black,fill=blue!7] at (0.25,-7.3) {(a new line)};
\node[why] at (7.0,-7.3) {\emph{proven}: the run has ended; the program has not printed this line};
\node[who] at (0,-8.2) {language model};
\node[txt] at (0.25,-8.2) {42};
\node[why] at (7.0,-8.2) {any words again};
\end{tikzpicture}
\caption{A recorded chat with the published model and the calculator compiled to standard instructions, and who writes what. Behind the blue part stand 3,091 tokens of the processor, which the user does not see. Theorem~\ref{thm:chat} says that the blue part is what the program prints on the official RISC-V model, and a new line, for every program that the theorem admits, every call and every text around it.}
\label{fig:chat}
\end{figure}

\begin{theorem}[the chat]\label{thm:chat}
Let the author's chat program write an answer whose first word does not close a tool call, with its layers computed by a library that does what Table~\ref{tab:rules} says. At the beginning let the recurrent state hold a program, memory and registers as the loader writes them, and let the official RISC-V model, with the settings of Theorem~\ref{thm:main}, be in the same state. Let no instruction word in the code memory be one of those that Section~\ref{sec:domain} leaves out: the author's own instructions, instructions on control registers, \op{mret}, \op{wfi}, and words that share the operation code of the two fences. And let the program neither load from the empty half of the page with the text buffer (addresses \texttt{0x8800} to \texttt{0x8FFF}) nor reach the last place of the code memory.

Then the text of the answer is the following, at every moment until the chat program ends it. The language model writes its words. When it closes a tool call, the text of the call, as far as the processor keeps it, is put into the text buffer of the official model, and this model goes on from where it stands. Every character that the program prints stands in the text, in this order. When the official model stops, by another system call, a fault or a jump out of the code memory, a new line follows. The model then stands behind the instruction that stopped it, with the registers and the memory from before that instruction, and the language model goes on.
\end{theorem}

The theorem does not say which words the language model writes; it holds for all of them. But it speaks of the two special tokens of a call. If the language model spells the same characters with other tokens, or writes the frame of an answer itself, the screen looks the same although no processor has run. Nothing is asked of the prompt either: the chat program reads the prompt first, then the loader writes the recurrent state, and it is proven that the processor never uses what else is left of the prompt. (This is why the first word must not close a call: the processor would start at a token where convolutions that it needs still see the prompt.) The text is the only possible one, by a second theorem: two such chats that begin in the same state differ first in a word of the language model. And the processor does not stand still. Since the last character it has written at most 13 tokens for each instruction that the official model has made, and 14 more. Of a call the processor keeps the first 16 bytes of each of the first 79 tokens, and those of the last one. Registers and memory last from call to call within one answer; for the next question the chat program starts again from the loaded state. (In this state the program waits for its first call. What it does before, up to its first system call 93, the author's software runs in an emulator.) The chat program ends an answer after 60,000 tokens of the processor or after a chosen number of tokens of the text, 600 if the user does not choose; the printed ones count, too. At a printed number that names no character it stops with an error. Started from the command line it also ends an answer where an emulator that it runs beside the model expects another token, as in the call after a fault (Appendix~\ref{app:chats}).

The two conditions on what the program does can be replaced by one on the tokens. At the first place the processor ends the run with a fault, and at the second one, too, if no instruction stands in the last place of the code memory. So if no fault stands among its tokens, the text is right without them; this is a theorem as well. The user does not see a fault. The chat program shows only the text, and what the program prints then breaks off with the new line.

\subsection{Three programs}\label{sec:programs}

\paragraph{The calculator.} The author's calculator uses six instructions for long numbers that RISC-V does not have. We compiled its source with functions in standard instructions in their place, into 2,734 instruction words, and checked the conditions of Theorem~\ref{thm:chat} on each of them in Lean. So with this calculator the user reads exactly what the official RISC-V model prints, as long as no fault stands among the tokens of the processor; in 13{,}323 test calls on an emulator there was none, and all printed what the original prints. That its source text always calculates correctly is not proven. For one call we have checked it. Lean computes all 2,606 instructions that the calculator needs for 17 + 25, and proves: in every chat that begins with the calculator as it is loaded and whose first call is this one, as the published model writes it, the user reads 42 behind it, after at most 33,900 tokens of the processor.

\paragraph{A sum.} For one program we can say more. It has 107 instructions and adds the numbers of a tool call. The published model writes its calls in a fixed form, and the \emph{expression} is what stands behind the second sign \texttt{>} after the opening tag, up to the next \texttt{<}, as the processor keeps it. We call it a plain sum if it consists of numbers in decimal digits with plus signs between them; blanks and line ends may stand around a number, but not inside it. (Of the 6,881 tokens with more than 16 bytes the processor keeps the first 16. A plain sum on the screen is nevertheless the same sum for the program, unless the call holds one of 252 special tokens that it does not keep in full; see Appendix~\ref{app:chats}.)

\begin{theorem}[sums]\label{thm:sum}
Let the author's chat program run as in Theorem~\ref{thm:chat}, with this program loaded. Then, whatever the language model writes, the program answers each tool call of at most 80 tokens with one of two things, in the same frame as the author's calculator. If the expression of the call is a plain sum, the answer is the decimal digits of its value. For every other text it is the word \texttt{error}. The user reads this answer behind the call, or the beginning of it while the processor is still writing. No fault occurs, and if the processor keeps $n$ bytes of the call, the answer is complete after at most $3{,}100+126\,n$ of its tokens.
\end{theorem}

So a complete answer to such a call, one that is closed by \texttt{</tool\_response>}, is never a wrong number. For two numbers a call has room for 57 digits in all, divided between them in any way; that makes more than $10^{58}$ pairs. (The published model mostly puts blanks around the plus sign, and then there is room for 56.) From the kept bytes of the call to the tokens of the answer everything is proven, for a machine that does what Table~\ref{tab:rules} says and for a state that was loaded rightly. The bound on the tokens matters because the chat program ends an answer after 60,000 tokens of the processor, over all its calls, and could then cut a number off. By the theorem a call with up to 450 bytes needs fewer. A call for the sum of two numbers, as the model writes it, has at most 125, one for each character, so the first three such calls of an answer stay below this limit. (The limit for the text can still end an answer.) (In 46,000 runs on an emulator, none of them against the theorem, a call took at most 8,866 tokens.) The bound of 80 tokens is needed. Of a longer call the program reads a text with a hole, and then it can be wrong: for a call with 195 tokens it answered 144 where the sum was 182.

\paragraph{A hash.}\label{sec:sha} A third program of 136 instructions computes the widely used hash function SHA-256. It is proven to follow the standard \citep{nist2015sha}, and with Theorem~\ref{thm:main}: for every message of up to 55 bytes, padded as the standard says, the last eight values before the end of the run are its hash. There are more than $10^{132}$ such messages (Appendix~\ref{app:tests}).

\subsection{What is assumed about the machine}\label{sec:exact}

\begin{table}[t]
\centering\footnotesize
\begin{tabular}{@{}P{0.16\linewidth}P{0.55\linewidth}P{0.23\linewidth}@{}}
\toprule
operation & what is assumed & how it was tested \\
\midrule
sum of products & The products of a row are added in any order. Each product and each addition may be rounded once. Such a rounding gives the true number if 24 significant bits are enough for it, and otherwise a number that is off by at most one part in $2^{23}$; this number may keep more than 24 bits, as in some matrix units. So no partial sum is rounded to 16 bits. & makers' documents or measurements, and a search for results that this forbids (Section~\ref{sec:rules}) \\
\addlinespace
one addition, product or division & The result is the 32-bit number nearest to the true one, and of two that are equally near the even one, as the standard IEEE~754 asks. Where the code divides by a fixed number, the library may multiply by its rounded inverse instead, as PyTorch does on graphics cards. In the write to the state the product may also go into the addition unrounded. & makers' documents; 4.5 billion additions, differences and products, 0.3 billion divisions, and the case on which written rows depend (Section~\ref{sec:rules}) \\
\addlinespace
rounding to 16 bits & To the nearest 16-bit number, and of two that are equally near to the even one. & every 32-bit number from $2^{-126}$ up \\
\addlinespace
SiLU, sigmoid & At a 16-bit number $y$: SiLU gives $y$ if $y\ge128$, and 0 if $y\le-128$ or $y=0$. The sigmoid gives 1 if $y\ge128$ and 0 if $y\le-128$. & every 16-bit number \\
\addlinespace
inverse root & From $2^{-20}$ up its square times the argument is 1 up to one part in $2^{20}$. At 16{,}384 it is exactly $1/128$. & every 32-bit number from $2^{-20}$ up \\
\addlinespace
softplus, exponential & The three decays that occur are 1, $1/2$ (off by at most $2^{-23}$) and 0. In the choice of the token the greatest score is subtracted first. The exponential is 1 at 0, between 0 and 1 below 0, and 0 from $-128$ down. & every number named \\
\addlinespace
two constants & The code divides by a number whose square is 128 up to one part in $2^{22}$, and the softplus of 0 and of 128 are numbers inside the range. The results of inverse root, softplus and exponential are 32-bit numbers. & the numbers themselves \\
\addlinespace
random drawing & A token with probability 0 is never drawn. & source code; not strictly true on CPUs (Section~\ref{sec:limits}) \\
\addlinespace
unused numbers & The numbers that a run never uses are finite. & no run has shown another \\
\bottomrule
\end{tabular}
\caption{What the theorem assumes about the machine, and how far each line was tested. Of the lines about arithmetic only the first two speak about more cases than one can try. Each function is assumed to give the same result whenever it gets the same number. Below $2^{-126}$, where the formats lose digits, a result of the layers only has to be as small, and in the choice of the token a quotient or a difference has to be the nearest number of the format; above $2^{127}$ nothing is assumed. That no number that matters gets there is proven.}
\label{tab:rules}
\end{table}

The weights and the stream are 16-bit numbers with eight significant bits (bfloat16). Inside an operation PyTorch should use 32 bits, which hold 24 significant bits, and round at the end. Chips and libraries differ in one point above all: the order in which they add the products of a row, and where they round in between. Table~\ref{tab:rules} leaves both open. The definition of a run in Lean follows the published code line by line, with the line of the code as its comment, and a recording of what PyTorch really executes agrees with it, operation by operation (Section~\ref{sec:rules}). On a machine that does not do what Table~\ref{tab:rules} says, the theorems say nothing, and the processor may go wrong there. We found such a machine.

Before the theorems on a real machine stands one that assumes nothing about chips and libraries. In it nothing is rounded, and the few functions are replaced by what they are at the inputs that occur, up to rounding. All theorems rest on the three standard axioms of Lean's library and on nothing else, apart from Table~\ref{tab:rules}, which stands in them as a hypothesis. No step was handed to a compiled program or to an outside solver.

\subsection{What is covered}\label{sec:domain}

All 37 base instructions of RV32I that compute, load, store, jump or branch; \op{fence} and \op{fence.i}, which do nothing here; the eight instructions for multiplication and division (M), with the divisor 0 and the one overflow; the three that add a shifted number (Zba); \op{ebreak} and illegal words, which end a run with a fault; and system calls: the number 93 ends a run, the number 1 prints (in Theorem~\ref{thm:chat} only), and any other number is a fault. Not covered are the instructions that the author added, the instructions on control registers (the processor reads the counters, \op{misa} and \op{mhartid} as fixed values, and the official model, in our setting, has none of them), two instructions for operating systems (\op{mret} and \op{wfi}), and the words that share the operation code of the two fences, which the processor skips where the specification calls them illegal. Two cases at the edges of the memory are left out as well: a program that runs past the last word of the code memory (the missing fault), and loads from the empty half of the page that holds the text buffer, because the official model knows whole pages only. Appendix~\ref{app:instructions} has the exact list, the settings of the official model and the conditions on the start.

\subsection{Can the hypotheses be met?}\label{sec:hypotheses}

A theorem with a hypothesis that nothing satisfies is true and says nothing. This is not a remote danger. It happened to us twice: a hypothesis on the next token, and later one on faults, was so wide that no real run could meet it. Lean accepted both proofs without complaint. Since then every closing theorem has a partner, a theorem that says that all its hypotheses about the model and the run can hold at once. For Theorem~\ref{thm:main} it gives a run for every program, every content of registers and memory (of the text buffer only its 80 rows), and every choice of the functions that Table~\ref{tab:rules} allows. For Theorem~\ref{thm:chat} it gives a chat for every program that meets the conditions and prints only characters that have a token, every content of registers and memory and all words of the language model, and for Theorem~\ref{thm:sum} a chat with a call and its whole answer. In addition recorded runs of the published model were held against every hypothesis (Appendix~\ref{app:hypotheses}).
\section{How the proof goes}\label{sec:proof}

This section gives the ideas; Appendix~\ref{app:proof} has each of them in detail.

\paragraph{From the file to Lean.} The eleven layers hold \nWeights{} numbers that are not zero. They stand in Lean as data, as the 16-bit patterns of the file with their places; only two constants of the layer type, equal in all layers, are written into the definitions. Two programs, written separately, read the file again and compared: every number is used exactly once, and nothing is left over. The definition of the layers works on this data alone. It does not mention adders or registers. To prove something about a million numbers, though, one must know what they are for. The author's compiler is public, and it reproduces the stored layers bit for bit. We wrote its families of units and heads down in Lean, about a hundred, and Lean's kernel compares them with the data, unit by unit and row by row. So a mistake in our description, or in the author's compiler, could not slip into the theorems: the description serves the proof, and the statement is about the data.

\paragraph{Exact arithmetic.} Nearly every unit is a gate: a sum of conditions, each 0 or 1, minus their number plus 1. A few lemmas about this form, about comparing a number with a threshold and about reading a small table cover all \nUnits{} units. The adder cuts its 32-bit numbers into eight digits and decides for each whether it creates a carry or passes one on. The product of two numbers is a sum of 64 products of digits, added in columns. Division writes one hexadecimal digit of the quotient per token. For each kind of head one lemma says what a token does to the table: which row is overwritten, with what, and that nothing else changes. Kernel-checked tables show that at every place of every record exactly one of 61 cases applies, and the code columns spell the next token. Then one invariant ties the recurrent state to the abstract processor: these rows hold the registers, those the memory. The start token establishes it, and each token keeps it. Induction gives the theorem for any number of steps. At a token of the processor all columns of the original model are 0, and one column of the processor pushes the gates of the reading parts of the original layers below $-512$. So these layers add exactly 0, whatever they have stored from the text before.

\paragraph{Rounding.} With rounding, a million small errors could add up over a long run. They do not, because each step gives the exact number back. Two facts are behind this. \emph{Short numbers heal}: in exact arithmetic all numbers of the stream have at most eight significant bits, and if an operation is off by less than one part in 600, rounding to 16 bits returns such a number exactly. \emph{Sums of small multiples are exact}: if all products of a row are whole multiples of one power of two, and their sizes add up to at most $2^{24}$ times this power, then no rounding changes any partial sum, in whatever order the library adds. Both facts need bounds on the numbers in every row. We proved a range for each of the \nRanges{} values that the columns hold, and 236 relations between them, and Lean's kernel checks every unit and every row with them.

Two places need the last detail of the standard IEEE~754: the mark of a counter, when it is rounded to 16 bits, and the write to the state. The state holds 32-bit numbers, and a written row has to be exact. But the code does not overwrite; it computes the difference between the new and the old number and adds it to the old one. If the old number is $32+3\cdot2^{-18}$ and the new one 128, then the difference and the last sum both lie in the middle between two 32-bit numbers, and the result is 128 only because such numbers go to the even side. That no number that matters leaves the range of the formats is proven as well.

\paragraph{From one run to a chat.} In a chat the layers of the processor see every token, the words of the language model too. Text leaves the processor alone: at a word the heads that write to registers, memory and program counter are shut, so any text, however long, leaves them as they were. The numbers that a word has in the 2,560 columns of the original model enter only the norms. There they vanish beside the constant $2^{40}$; the theorem holds for any numbers up to $2^{16}$ in these columns. And a word is like a start token: nearly all values in the columns are at a word exactly what they would be at a start token put behind it, so the bounds that were proven for the runs hold for the text as well. Then one induction goes through the whole chat: words, a closing tag, the start token, one record after the other, a printed character, the end token, a new line, and words again.

\paragraph{The official model.} The specification of RISC-V International is written in the language Sail \citep{armstrong2019isa,sailriscv}. Its own compiler translated the parts that this processor needs, unchanged, into \nSailLines{} lines of Lean, which are not counted below. We prove that one step of it, which fetches, decodes and executes an instruction, equals a plain function of a few pages that can be read beside the manual. A second proof connects this function with the abstract processor, including the packed form in which a program is stored.

\paragraph{Checking the proof.} Our part of the Lean text has about \nLeanLines{} lines without the data. Building it from nothing takes 16 minutes on a server with eight processes, the largest of which needs 33~GB of memory. Two kernels then check the finished theorems once more from an empty start: nanoda \citep{bailey2026nanoda}, which was written independently, in 16 minutes with 64~GB, and Lean's own, in 68 minutes with 27~GB. Both accepted them.
\section{What is tested}\label{sec:tests}

Table~\ref{tab:rules} is about machines, and a statement about machines cannot be proven. This section says what we know; Appendix~\ref{app:tests} has the details, chip by chip.

\subsection{The machine, line by line}\label{sec:rules}

\paragraph{Functions and single operations.} On three chips, an NVIDIA L4, an AMD EPYC and an Intel Cascade Lake, we tried every line of Table~\ref{tab:rules} about a function at every number that it speaks about, up to 4.3 billion numbers for one line. None failed. In 4.5 billion additions, differences and products and 0.3 billion divisions, with many that lie in the middle between two results, the result was always the nearest number, and in the middle the even one.

\paragraph{Sums.} Nobody can try all sums. The makers' documents, or measurements where they say too little, show that all \nProcessors{} kinds of chips can add as Table~\ref{tab:rules} says; on one of them some versions of the library spoil it (Section~\ref{sec:elsewhere}). In addition we searched for results that the table forbids. For a row with two to five products a program goes through all orders of adding and all allowed roundings. In 18.4 million such rows on the three chips no other result came up. When an L4 or an A100 computes several tokens in one pass, it can add eight products at once and cut off small ones; that a whole row computed in this way fits the table is a theorem of its own, for the bit-exact model of \citet{khattak2025tensor} and for products that are 0 or at least $2^{-100}$ in size.

\paragraph{Every operation of a run.} The strongest test of the definition is a run of the model itself. A separate AI agent looked at everything that the published layers computed for two programs, on the L4 and on two x86 chips: each result of each operation, 8.4 billion numbers for the one program and 9.6 billion for the other. It computed every one of them again with exact numbers and compared it with its line in Table~\ref{tab:rules} and in the definition. None was outside. For every sum it found an order of adding, with allowed roundings, that gives exactly the machine's result.

\subsection{Whole runs and whole chats}\label{sec:chats}

\paragraph{Runs.} An interpreter computes the stored layers with whole numbers and powers of two, without any floating point. Beside it the published layers ran \nPrograms{} programs on an L4, \nPositions{} positions. All \nCompared{} numbers of the processor's columns were equal, and so was every next token. The separate agent computed all of them again with programs of its own, and found no difference.

\paragraph{Chats.} We ran the author's chat program, unchanged, on an L4. With the calculator that comes with it 25 questions led to 49 calls; all 324 million numbers behind the eleventh layer were the exact ones, and so was every one of the 201,587 tokens that the processor had to choose. The separate agent computed every operation at the tokens of the text in recorded chats again, as above, on the L4 and on an x86 chip, with the library's layers and with the chat program's own copy of them: 123 billion results, and with this copy 6 billion at tokens of the processor; none was outside Table~\ref{tab:rules}. The copy has the operations of the library in the same order; it leaves out heads without an output and cuts each matrix to the block that holds its numbers. The agent also put twelve recorded chats with 31 calls into the statement of Theorem~\ref{thm:chat}. The official model, executed in Lean along the tokens, printed at every place the character that stood in the chat.

\paragraph{Sums.} With the program of Theorem~\ref{thm:sum} the model answered twenty questions with sums of up to 15 numbers and 39 digits. Every sum was right. Two chats show what the theorem covers and what not. Asked for the sum of twenty numbers, the model wrote a call of 120 tokens, more than the theorem covers. The end of the expression was lost, and the model read \texttt{error}. It then split the sum on its own into two calls of ten numbers and a third one for their results, and got it right. In the other chat the processor wrote 9999999999999999999999999999, 28 digits, which is right. The sentence of the language model behind it repeats the number with 25 digits. The theorem covers the first number and not the second.

\subsection{Where it goes wrong}\label{sec:elsewhere}

\paragraph{A library that does not add in 32 bits.} On an ARM chip of the type Neoverse-V2, PyTorch 2.9.1 computes the product of a matrix with 16-bit numbers in blocks, and the partial sum of a row goes from block to block as a 16-bit number. A row with the weights $256$, $1$, $-256$ in three different blocks and the inputs 1 gives 0 there, not 1. The published model meets such rows. The smallest program that we found has two instructions: \op{addi} writes 15 into $x_5$, and \op{mul} writes $x_5\cdot x_5$ into $x_7$. Three units open that should stay closed, the last hexadecimal digit of the product becomes 2 instead of 1, and the model answers 226. Of eight recorded programs seven went wrong. The cause lies in the Arm Compute Library below PyTorch. Its makers repaired it in version 53, which PyTorch contains from 2.14.0 on; PyTorch 2.6 to 2.11 are wrong, and 2.12 and 2.13 only when several tokens are computed in one pass. The theorems say nothing about the machine as it comes, and that is as it should be: the same file is right on one machine and wrong on another, and Table~\ref{tab:rules} tells the two apart.

\paragraph{Many tokens in one pass.} When a prompt is read, many tokens are computed in one pass through the layers, by other routines than one token at a time. This concerns the processor when a finished run stands in the prompt. By default PyTorch allows an NVIDIA card to round partial sums to 16 bits, which Table~\ref{tab:rules} forbids. With one token at a time we saw no such sum, with several tokens we did; the author's software switches the permission off, and everybody should. And version 0.6.2 of flash-linear-attention, a library that speeds up these layers, rounds one product to 16 bits within a block of tokens. A register bit that was just set to 0 then reads as a tiny number, and the model chose another next token at \nChunkWrong{} of \nChunkPositions{} positions. Token by token this version was right in our tests.

\subsection{A search for errors over all values}\label{sec:fault}

Before the proof was finished we searched the exact layers for wrong results with a SAT solver, over all values at once, for each of \nKinds{} kinds of instruction and each place of its record. There is none. What the search did find is the missing fault. The word number of the program counter has 16 bits. After the last word of the code memory, at \texttt{0x7FFFC}, the processor goes on with the first word at \texttt{0x40000}, where the specification asks for an access fault. We confirmed it on the published model. No program that stays inside its code memory is affected, so no correct program is.
\section{Limits}\label{sec:limits}

\paragraph{The language model.} The theorems say nothing about its words. It has to call the processor when it should, to copy the question correctly, and to repeat the answer as it is. It can also make up something that looks on the screen like a call and its answer; only the tokens tell the difference.

\paragraph{The program.} Theorems~\ref{thm:main} and~\ref{thm:chat} say that programs run as RISC-V programs do, not that they are right. Only the sum and the hash are proven to compute what they should. The published calculator itself is not covered, because six of its instructions are no RISC-V instructions; the same source compiled without them is, as long as the processor reports no fault.

\paragraph{The machine.} The theorems are about the layer code of transformers 5.27.1, run operation by operation, with the file loaded in its own 16-bit format, on a library that computes as Table~\ref{tab:rules} says. For a version that changes a line of this code, or for the file loaded in 32 bits, they say nothing, and our test command does not notice it. PyTorch's compiler may fuse operations, and some extra packages replace the code by routines of their own. A new chip, a new version of a library or another setting needs the tests again. One command in the material tries them on a reader's own machine in about a minute. It ends with the first violation of Table~\ref{tab:rules}, or says that it found none; no such test can try every sum. When tokens are drawn at random on a CPU, PyTorch 2.9.1 can draw one with probability 0, about once in 20 billion tokens; this concerns Theorem~\ref{thm:main} only, because the chat program reads the tokens of the processor from the code columns. Other programs that run the file, such as vLLM or llama.cpp, and copies of it with fewer bits are outside, and we did not run them.

\paragraph{Long calls and long answers.} Of a call with more than 80 tokens the processor keeps the first 79 and the last one. Theorem~\ref{thm:chat} covers this, but the program then reads a text with a hole, and the user is not warned. After 60,000 tokens of the processor in one answer, over all its calls, or after 600 tokens of text, unless the user asks for more, the chat program stops, and the answer breaks off, perhaps within a number. In our chats the limit for the processor was reached once, in the 16th call of an answer, before its first digit, and the limit for the text three times, in the language model's own words.

\paragraph{The start.} Program, memory and registers are written into the recurrent state by ordinary software. The theorems say what it must write. On \nLoader{} states we compared what the author's software and our own write with it, and found no difference; behind a call of more than 80 tokens, which Theorem~\ref{thm:main} leaves out, one counter differs. That the software always writes the right state is not proven.

\paragraph{What we trust.} Lean's kernel checks that the proof is right, not that the statements mean what this paper says. For that one has to read them and the \nDefs{} definitions under them, \nDefLines{} lines with their comments, beside the listings of two of the three programs; a guide in the material says in which order. We also trust the transcription of the published layer code and of the chat program into Lean, the tokenizer, which turns tokens into the characters on the screen, the official specification and its translation, Table~\ref{tab:rules} as far as documents and tests carry it, and the small programs that brought the numbers of the file into Lean. A separate AI agent checked all of this. It is not a person, and it is of the same kind as the AI tools that helped with the proof; it started from nothing and had only the files. No reader from outside has checked the definitions so far.
\section{Related work}\label{sec:related}

\paragraph{Computers in weights.} That networks can compute anything is old \citep{siegelmann1995computational}, and transformers that run programs \citep{giannou2023looped} and compilers that turn programs into transformer weights \citep{lindner2023tracr,shaw2025alta} are known. In 2026 whole processors were compiled into public language models, by Qwenputer and a series of works that followed it, up to one that runs Linux \citep{agrawal2026qwenputermodel,agrawal2026chip8,fermion2026qwenlinux}. All of them were tested, not proven. Others build on the processor and take it as given, for example a guard that checks the model's own tool calls \citep{galego2026qwenguard}. Processors in networks made for the purpose come with proofs of different strength (Table~\ref{tab:related}). The nearest to ours is Norton's \citep{norton2026universal}: that network executes a computer whose only instruction subtracts and branches, for every program and any number of steps, proven in Rocq. Its weights are $-1$, 0 and 1, and the machine is defined in the same work. A RISC-V processor in a network made for the purpose, by the same author, is so far tested \citep{norton2026threshold}.

\paragraph{Proofs about networks.} Several works of 2026 prove properties of small trained or hand-written transformers in Lean \citep{alvarez2026verified,huang2026verified,dsouza2026guaranteed,lince2026trained}. Norton has formalised the forward pass of three public models, among them a small Qwen3.5 \citep{norton2026pretrained}. That a layer of our kind can overwrite one row of its state and keep the others was proven by Sun for an idealised layer \citep{sun2026linear} and by Crick for one byte, with rounding \citep{crick2026memory}. We use the same mechanism for a whole processor and any number of steps.

\paragraph{Rounding.} Libraries for proofs about floating-point numbers exist \citep{boldo2011flocq}, and one in Lean gives networks a meaning with 32-bit numbers \citep{george2026torchlean}. For numerical programs there are proofs that hold for every rounding that a chip or a compiler may choose \citep{boldo2011proofs}, error bounds that hold for sums in any order \citep{kellison2023laproof}, and a verified compiler that may reorder floating-point operations \citep{becker2019icing}. That a network proven in exact arithmetic can fail on a real machine is known, too \citep{jia2021exploiting,zombori2021fooling}. Here the rounding is part of the theorem.

\paragraph{Processors in hardware.} Theorems that reach from a processor in hardware to what a program on it prints or does are known, too \citep{bevier1989approach,loow2019verified,erbsen2021integration}. Our Theorem~\ref{thm:sum} has their form, for a processor made of weights. Processor designs have been proven against the official RISC-V model by model checking \citep{ploix2025comprehensive} and in Lean \citep{cao2026theoremv}; the same was done for the circuits of a zero-knowledge machine \citep{sun2026openvm}. An audit of twelve public Lean projects about hardware found none whose main result is both checked by the kernel and about the artefact itself \citep{mahmud2026trust}. We use the same specification, and the theorems are about the numbers of the published file.
\section{Conclusion}

The computer inside this public language model does what it should. For every covered program its steps are those of the official RISC-V model, and so is what it prints into the chat, whatever the language model writes around it, on every machine that does what Table~\ref{tab:rules} says. For two small programs the results are proven right as well. The places where the processor differs from the specification are known. Two things made the proof possible. The weights were computed by a program, so they can be named, and nearly all their numbers have few significant bits, so they can be reasoned about, rounding included. We expect both of other programs that a compiler writes into weights. Such programs need not be trusted because they passed tests. They can be proven, once, for everybody who runs the file with this code, and the proof says what a machine has to do to run it.
\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.
\bibliographystyle{plainnat}
\bibliography{refs}
\appendix
\section{The statement in Lean}\label{app:statements}

The texts of this section are cut out of the Lean files word for word. All numbers are rational, as floating-point numbers are. First what is assumed of a library (Table~\ref{tab:rules}): \texttt{Op32} is one rounding inside a sum, \texttt{Ieee32} one operation on two stored numbers, and \texttt{Lim} adds the limits of the format. \texttt{round8} is rounding to the nearest number with eight significant bits, in the middle to the even one.

\begin{lstlisting}[style=lean]
/-- a number with at most 24 significant bits: what a 32-bit float can hold -/
def Bits24 (x : ℚ) : Prop := ∃ z e : ℤ, |z| ≤ 2 ^ 24 ∧ x = z * (2 : ℚ) ^ e

/-- **One rounding in 32 bits.**  Where the true value is `x` the machine gets `y`: the true value itself if it has at most 24 significant bits, and otherwise a number that is off by at most one part in `2 ^ 23`.
Rounding to the nearest number does this (with half of the error), and so do cutting off and rounding to odd, which some matrix units and dot-product instructions use.  `y` need not have 24 bits: inside such a unit a partial sum
can keep a few more. -/
structure Op32 (x y : ℚ) : Prop where
  exact : Bits24 x → y = x
  close : |y - x| ≤ |x| / 2 ^ 23

/-- **One operation on two numbers that are stored in 32 bits**: an addition, a product or a division.  The result is the 32-bit number that is nearest to the true value `x`; where two are equally near, it is the even one,
which has at most 23 significant bits.  This is what the standard IEEE 754 asks of these operations.  (Sums of many products, which special instructions may compute, are asked for less: `Sum32` with `Op32`.) -/
structure Ieee32 (x y : ℚ) : Prop where
  bits : Bits24 y
  near : ∀ z, Bits24 z → |y - x| ≤ |z - x|
  even : ∀ z, Bits24 z → |z - x| = |y - x| → z = y ∨ ∃ m e : ℤ, |m| ≤ 2 ^ 23 ∧ y = m * (2 : ℚ) ^ e

/-- **The range of both formats**: 0, and every size from `2 ^ -126` to `2 ^ 127`.  These numbers they hold with all their digits. -/
def InRange (x : ℚ) : Prop := x = 0 ∨ 1 / 2 ^ 126 ≤ |x| ∧ |x| ≤ 2 ^ 127

/-- **One operation with the limits of the format.**  Where the true value `x` is in range, the machine does what `op` says.  Of a value below the range it makes some number that is as small: 0, or a number with fewer digits.
Of a value above the range nothing is said. -/
structure Lim (op : ℚ → ℚ → Prop) (x y : ℚ) : Prop where
  inside : InRange x → op x y
  below : |x| ≤ 1 / 2 ^ 126 → |y| ≤ 1 / 2 ^ 126

/-- **Rounding a 32-bit number to 16 bits**, with the limits of the format: to the nearest number with eight significant bits, in the middle between two to the even one (`round8`), where the number is in range. -/
structure Round16 (x y : ℚ) : Prop where
  inside : InRange x → y = round8 x
  below : |x| ≤ 1 / 2 ^ 126 → |y| ≤ 1 / 2 ^ 126 ∧ ∃ z e : ℤ, |z| ≤ 2 ^ 8 ∧ y = z * (2 : ℚ) ^ e

/-- **A sum in 32 bits, in any order.**  `s` is got from the terms `ts` by adding two partial sums at a time.  A term (a product) may be rounded before it is added (`prod`), and every addition of two numbers that are not 0 may be
rounded (`radd`) or not (`add`), as `op` says.  So the library may round after every addition, after every product, after two products at once (dot-product instructions), or only at the end (an adder that keeps more bits), and it
may add a block of products at once and cut the small ones off (matrix units: `Sum32.block` in Chip/LibBlock.lean).  What is left out is a library that rounds a partial sum to fewer than 32 bits. -/
inductive Sum32 (op : ℚ → ℚ → Prop) : List ℚ → ℚ → Prop
  | none : Sum32 op [] 0
  | one (t : ℚ) : Sum32 op [t] t
  | prod {t y : ℚ} : op t y → Sum32 op [t] y
  | add {a b : List ℚ} {x y : ℚ} : Sum32 op a x → Sum32 op b y → Sum32 op (a ++ b) (x + y)
  | radd {a b : List ℚ} {x y z : ℚ} : Sum32 op a x → Sum32 op b y → x ≠ 0 → y ≠ 0 → op (x + y) z → Sum32 op (a ++ b) z
  | order {a b : List ℚ} {x : ℚ} : a.Perm b → Sum32 op a x → Sum32 op b x

/-- A row of a matrix, a convolution, a single product or the sum with the stream, as a library computes it: a sum in 32 bits, rounded to 16 bits. -/
def LibRow (ts : List ℚ) (out : ℚ) : Prop := ∃ s, Sum32 (Lim Op32) ts s ∧ Round16 s out

/-- **The functions of a library.**  `silu16`, `silu` and `sigm` are functions of one 16-bit number: `silu16` is the activation of a 16-bit tensor, which gives 16-bit numbers again, `silu` the one of the output gates, which are
brought to 32 bits before (`gate.to(torch.float32)`), and gives 32-bit numbers; `rsqrt`, `softplus` and `exp` of one 32-bit number.  Each line can be tested for every number it speaks about. -/
structure Lib where
  silu16 : ℚ → ℚ
  silu16_id : ∀ y, 128 ≤ y → silu16 y = y
  silu16_zero : ∀ y, y ≤ -128 ∨ y = 0 → silu16 y = 0
  silu : ℚ → ℚ
  silu_id : ∀ y, 128 ≤ y → silu y = y
  silu_zero : ∀ y, y ≤ -128 ∨ y = 0 → silu y = 0
  sigm : ℚ → ℚ
  sigm_one : ∀ y, 128 ≤ y → sigm y = 1
  sigm_zero : ∀ y, y ≤ -128 → sigm y = 0
  /-- the inverse square root -/
  rsqrt : ℚ → ℚ
  rsqrt_close : ∀ x, 1 / 2 ^ 20 ≤ x → 0 < rsqrt x ∧ |rsqrt x ^ 2 * x - 1| ≤ 1 / 2 ^ 20
  /-- the key that marks one row has the length 128 -/
  rsqrt_one : rsqrt 16384 = 1 / 128
  softplus : ℚ → ℚ
  exp : ℚ → ℚ
  /-- the values of these functions are 32-bit numbers -/
  bits : ∀ x, Bits24 (rsqrt x) ∧ Bits24 (softplus x) ∧ Bits24 (exp x)
  /-- two values that the decay uses are ordinary numbers of the format: the logarithm of 2, and about 128 -/
  plus_range : InRange (softplus 0) ∧ InRange (softplus 128)
  /-- decay number 0: everything stays -/
  decay_keep : softplus (-110) = 0 ∧ exp 0 = 1
  /-- decay number 110: a half -/
  decay_half : |exp (-softplus 0) - 1 / 2| ≤ 1 / 2 ^ 23
  /-- decay number 238: nothing stays -/
  decay_clear : exp (-softplus 128) = 0
  /-- the number by which queries are divided -/
  root : ℚ
  root_close : 0 < root ∧ |root ^ 2 / 128 - 1| ≤ 1 / 2 ^ 22
\end{lstlisting}

The norms, line by line. The comments hold the lines of the published code.

\begin{lstlisting}[style=lean]
/-- **What stands for `1 / d`** where the code divides all entries of a tensor by one number `d`.  Either the library divides; then this is the true inverse, and only the quotient is rounded.  Or it multiplies with the inverse of `d`
rounded to 32 bits, as PyTorch does on a graphics card for a number of the program; then the inverse is rounded, and the product again. -/
def OneOver (d c : ℚ) : Prop := c = 1 / d ∨ Ieee32 (1 / d) c

/-- **The lines that make the factor of a norm**, the same in both classes: `torch.rsqrt(x.pow(2).mean(-1, keepdim=True) + eps)`.  `x`: a vector of `N` numbers; `s`: the sum of its squares; `c` stands for `1 / N`; `m`: the mean;
`e`: the 32-bit number for `eps`; `t`: the argument of the inverse root; `f`: the factor. -/
structure FactorLines (L : Lib) (N : ℕ) (x : ℕ → ℚ) (f s c m e t : ℚ) : Prop where
  /-- `x.pow(2)`, and the sum in `.mean(-1, keepdim=True)`, in any order.  A square may be rounded before it is added, and below the range it may become 0.  This does happen: after a long tool call a counter of `2 ^ -80` stands in the
  stream, and its square becomes 0. -/
  sum : Sum32 (Lim Op32) (squares N x) s
  /-- the division in `mean`: by `N`, or with the rounded inverse of `N` … -/
  inv : OneOver N c
  /-- … and its result -/
  mean : Lim Ieee32 (s * c) m
  /-- `self.eps`, which is `1e-6` -/
  eps : Ieee32 (1 / 10 ^ 6) e
  /-- `... + self.eps` -/
  add : Lim Ieee32 (m + e) t
  /-- `torch.rsqrt(...)` -/
  root : f = L.rsqrt t

/-- **The lines for one entry in `Qwen3_5RMSNorm`**, the norm before each half of a layer and behind the last layer.  `f`: the factor of the vector; `g`: the stored weight; `x`, `nx`: the entry and its result, in 16 bits. -/
structure EntryLines (f g x nx p w q : ℚ) : Prop where
  /-- `x * torch.rsqrt(...)` -/
  scale : Lim Ieee32 (x * f) p
  /-- `1.0 + self.weight.float()` -/
  gain : Lim Ieee32 (1 + g) w
  /-- `output * (1.0 + self.weight.float())` -/
  prod : Lim Ieee32 (p * w) q
  /-- `output.type_as(x)` -/
  out : Round16 q nx

/-- **The lines for one entry in `Qwen3_5RMSNormGated`**, the norm inside a recurrent layer, up to the product with the gate.  `f`: the factor of the vector; `w`: the stored weight; `x`, `y`: the entry and its result, in 16 bits. -/
structure InnerLines (f w x y p a : ℚ) : Prop where
  /-- `hidden_states = hidden_states * torch.rsqrt(variance + self.variance_epsilon)` -/
  scale : Lim Ieee32 (x * f) p
  /-- `hidden_states.to(input_dtype)` -/
  short : Round16 p a
  /-- `hidden_states = self.weight * ...`: 16 bits times 16 bits, with a result in 16 bits -/
  weight : Round16 (w * a) y
\end{lstlisting}

One step of a recurrent layer.

\begin{lstlisting}[style=lean]
/-- `l2norm` of the code, `x * torch.rsqrt((x * x).sum() + 1e-6)`: `e` is the 32-bit number for `10 ^ -6`, `s` the sum of the squares, `t` the argument of the inverse root, and `u` the result. -/
def LibUnit (L : Lib) (x u : ℕ → ℚ) : Prop :=
  ∃ e s t : ℚ, Ieee32 (1 / 10 ^ 6) e ∧ Sum32 (Lim Op32) (products x x) s ∧ Lim Ieee32 (s + e) t ∧ ∀ i, i < 128 → Lim Ieee32 (x i * L.rsqrt t) (u i)

/-- **The lines of the step**, for one value head.  `Q`, `K`, `V`: query, key and value, 16-bit numbers; `a`, `b`: decay number and write number, 16-bit numbers; `S`, `S'`: the state before and behind, 128 rows and
columns; `out`: what is read, in 16 bits.  Between the lines the code keeps the numbers `h`, `g` (decay), `q`, `k` (query and key of length 1), `u` (query divided by the root of 128), `S1` (state behind the decay),
`m` (`kv_mem`: what the state holds for the key), `w` and `δ` (`delta` before and behind the product with the gate). -/
structure StepLines (L : Lib) (Q K V : ℕ → ℚ) (a b : ℚ) (S S' : St) (out : ℕ → ℚ) (h g : ℚ) (q k u : ℕ → ℚ) (S1 : St) (m w δ : ℕ → ℚ) : Prop where
  /-- `a.float() + self.dt_bias`; the stored `dt_bias` is -110 -/
  shift : Lim Ieee32 (a + -110) h
  /-- `g = -self.A_log.float().exp() * F.softplus(...)`; the stored `A_log` is 0 -/
  rate : Lim Ieee32 (-L.exp 0 * L.softplus h) g
  /-- `query = l2norm(query)` -/
  query : LibUnit L Q q
  /-- `key = l2norm(key)` -/
  key : LibUnit L K k
  /-- `query = query / (query.shape[-1] ** 0.5)`; where the library multiplies with a rounded inverse instead, `L.root` is 1 divided by this inverse -/
  root : ∀ i, i < 128 → Lim Ieee32 (q i / L.root) (u i)
  /-- `last_recurrent_state = last_recurrent_state * decay.exp()` -/
  decay : ∀ r c, r < 128 → c < 128 → Lim Ieee32 (S r c * L.exp g) (S1 r c)
  /-- `kv_mem = (last_recurrent_state * k_t).sum(dim=-2)` -/
  mem : ∀ c, c < 128 → Sum32 (Lim Op32) (products (fun r => S1 r c) k) (m c)
  /-- `v_t - kv_mem` -/
  diff : ∀ c, c < 128 → Lim Ieee32 (V c - m c) (w c)
  /-- `delta = (v_t - kv_mem) * beta_t`, with `beta = b.sigmoid()` -/
  gate : ∀ c, c < 128 → Lim Ieee32 (w c * L.sigm b) (δ c)
  /-- `last_recurrent_state = last_recurrent_state + k_t * delta`; the product is rounded first, or goes into the addition as it is -/
  write : ∀ r c, r < 128 → c < 128 → ∃ p, (Lim Ieee32 (k r * δ c) p ∨ p = k r * δ c) ∧ Lim Ieee32 (S1 r c + p) (S' r c)
  /-- `core_attn_out = (last_recurrent_state * q_t).sum(dim=-2)`, then `.to(initial_dtype)`, 16 bits -/
  read : ∀ c, c < 128 → LibRow (products (fun r => S' r c) u) (out c)

/-- **One step of a recurrent layer as the code does it.**  The state before the step holds finite 32-bit numbers, and the lines of the code lead to the state `S'` and to the numbers `out`.

That no entry of the state is infinite or undefined is an assumption for those entries whose value no theorem gives: rows 2 to 127 in the states of the four counters, which are always multiplied with a 0 of the key and of the
query.  All other entries are known at every position of a run. -/
def LibStep (L : Lib) (Q K V : ℕ → ℚ) (a b : ℚ) (S S' : St) (out : ℕ → ℚ) : Prop :=
  (∀ r c, r < 128 → c < 128 → Finite32 (S r c)) ∧ ∃ (h g : ℚ) (q k u : ℕ → ℚ) (S1 : St) (m w δ : ℕ → ℚ), StepLines L Q K V a b S S' out h g q k u S1 m w δ
\end{lstlisting}

One position of a run, operation by operation in the order of the code; the numbers in brackets count the operations. \texttt{hd l} and \texttt{ff l} are the stored numbers of the heads and units of part $l$, as data; the eleven layers have 22 parts. \texttt{LibAllGo} goes through the 32 original layers in the same way; what a layer reads from its own state may be any finite number.

\begin{lstlisting}[style=lean]
/-- **The 3,968 columns of the stream**: the 1,408 machine columns `x`, which are numbered first here, and the 2,560 original columns `o` -/
def mix (x : Col) (o : ℕ → ℚ) : ℕ → ℚ := fun k => if k < 1408 then x k else o (k - 1408)

/-- a row of a matrix without bias (`nn.Linear`) times the normed stream -/
def LibLin (nx : Col) (es : List (ℕ × ℕ)) (v : ℚ) : Prop := LibRow (termsOf nx es) v

/-- **The lines of one unit** of `Qwen3_5MLP`: `g` and `u` are 16-bit numbers, and so is the result `p`. -/
structure UnitLines (L : Lib) (nx : Col) (r : Raw) (g u p : ℚ) : Prop where
  /-- [17] `self.gate_proj(x)` -/
  gate : LibLin nx r.gate g
  /-- [17] `self.up_proj(x)` -/
  up : LibLin nx r.up u
  /-- [18, 19] `self.act_fn(...) * ...`; the activation is the SiLU, of a 16-bit tensor with a 16-bit result -/
  prod : LibRow [L.silu16 g * u] p

/-- **The lines of a feed-forward part.**  `x` and `y` are the 1,408 machine columns of the stream before and behind, and `o` the numbers in the 2,560 original columns; `nx` and `no` the normed stream in both, `ps` the results of the units,
`d` what the part adds.  For the original columns a machine layer has only zeros stored: no unit reads `no`, and the part adds nothing to `o`. -/
structure FFLines (L : Lib) (units : List Raw) (o : ℕ → ℚ) (x y nx : Col) (no : ℕ → ℚ) (ps : List ℚ) (d : Col) : Prop where
  /-- [16] `hidden_states = self.post_attention_layernorm(hidden_states)`, over all 3,968 columns; the stored gains of a machine layer are 0 -/
  norm : LibNorm L 3968 (mix x o) (mix nx no)
  /-- [17, 18, 19] `self.act_fn(self.gate_proj(x)) * self.up_proj(x)` -/
  results : LibUnits L nx units ps
  /-- [20] `self.down_proj(...)` -/
  down : ∀ s, s < 1408 → LibRow (downTerms s units ps) (d s)
  /-- [21] `hidden_states = residual + hidden_states` -/
  sum : ∀ s, s < 1408 → LibRow [x s, d s] (y s)

/-- **One channel of query, key or value behind the convolution** [5, 6] (`causal_conv1d_update`).  `c k r`: what row `r` of `in_proj_qkv` gave `k` positions back; the four weights of the channel stand in `r.taps`.
`out = F.conv1d(hidden_states_new, weight.unsqueeze(1), ...)`, then `out = ACT2FN[activation](out)`, the SiLU of a 16-bit tensor. -/
def LibChan (L : Lib) (c : ℕ → RRow → ℚ) (r : RRow) (v : ℚ) : Prop :=
  ∃ w, LibRow [val16 (r.taps.getD 0 0) * c 0 r, val16 (r.taps.getD 1 0) * c 1 r, val16 (r.taps.getD 2 0) * c 2 r, val16 (r.taps.getD 3 0) * c 3 r] w ∧ v = L.silu16 w

/-- **The lines of one value head** (number `w` of its key head `h`).  `Q`, `K`: query and key; `T`, `T'`: the state before and behind the position; `f`: what the head hands to `out_proj`.  Between the lines the code keeps the value
`V`, the output gate `z`, the decay number `a`, the write number `b`, what is read from the state, `o`, and the same normed, `y`. -/
structure ValueLines (L : Lib) (nx : Col) (c : ℕ → RRow → ℚ) (h : List RRow) (w : ℕ) (Q K : ℕ → ℚ) (T T' : St) (f V z o y : ℕ → ℚ) (a b : ℚ) : Prop where
  /-- [5, 6] `value`, a part of `mixed_qkv = causal_conv1d_forward(self.conv1d, mixed_qkv, ..., activation=self.activation)` -/
  value : ∀ i, i < 128 → AtRow (kind (2 + w) h) i (LibChan L c) (V i)
  /-- [4] `z = self.in_proj_z(hidden_states)` -/
  gate : ∀ i, i < 128 → AtRow (kind (4 + w) h) i (fun r => LibLin nx r.es) (z i)
  /-- [4] `a = self.in_proj_a(hidden_states)` -/
  decay : AtRow (kind (6 + w) h) 0 (fun r => LibLin nx r.es) a
  /-- [4] `b = self.in_proj_b(hidden_states)` -/
  write : AtRow (kind (8 + w) h) 0 (fun r => LibLin nx r.es) b
  /-- [7 to 11] `beta = b.sigmoid()`, `g = -self.A_log.float().exp() * F.softplus(a.float() + self.dt_bias)`,
  `core_attn_out, last_recurrent_state = torch_recurrent_gated_delta_rule(query, key, value, g=g, beta=beta, initial_state=recurrent_state, ...)`: these lines stand in `LibStep` -/
  step : LibStep L Q K V a b T T' o
  /-- [12] `Qwen3_5RMSNormGated`: `hidden_states = hidden_states * torch.rsqrt(variance + self.variance_epsilon)`, `hidden_states = self.weight * hidden_states.to(input_dtype)`; the stored weight is 1 -/
  norm : LibNormIn L 128 (fun _ => 1) o y
  /-- [13] `hidden_states = hidden_states * ACT2FN[self.activation](gate.to(torch.float32))`, the SiLU in 32 bits, and `hidden_states.to(input_dtype)` -/
  gated : ∀ i, i < 128 → LibRow [y i * L.silu (z i)] (f i)

/-- **The lines of one key head** with its two value heads at one position; a value head without an output row (`kind (10 + w) h`) has no stored number and hands on nothing. -/
structure LibHead (L : Lib) (nx : Col) (c : ℕ → RRow → ℚ) (h : List RRow) (T T' : ℕ → St) (f : ℕ → ℕ → ℚ) : Prop where
  /-- [4] `mixed_qkv = self.in_proj_qkv(hidden_states)`: the rows of query, key and values; the convolution remembers these numbers -/
  now : ∀ t, t < 4 → ∀ r ∈ kind t h, LibLin nx r.es (c 0 r)
  /-- [5, 6] `query` and `key`, the other parts of `causal_conv1d_forward(...)`, and the value heads -/
  run : ∃ Q K : ℕ → ℚ, (∀ i, i < 128 → AtRow (kind 0 h) i (LibChan L c) (Q i)) ∧ (∀ i, i < 128 → AtRow (kind 1 h) i (LibChan L c) (K i)) ∧
    ∀ w, w < 2 → kind (10 + w) h ≠ [] → ∃ (V z o y : ℕ → ℚ) (a b : ℚ), ValueLines L nx c h w Q K (T w) (T' w) (f w) V z o y a b

/-- **The lines of an attention part** (`Qwen3_5GatedDeltaNet` in a machine layer).  `x`, `y`: the machine columns of the stream before and behind, `o`: the numbers in the original columns; `nx` and `no` the normed stream in both, `f j w`
what value head `w` of key head `j` hands on, `d` what the part adds. -/
structure AttLines (L : Lib) (hs : List (List RRow)) (o : ℕ → ℚ) (x y : Col) (c : ℕ → ℕ → RRow → ℚ) (T T' : ℕ → ℕ → St) (nx : Col) (no : ℕ → ℚ) (f : ℕ → ℕ → ℕ → ℚ) (d : Col) : Prop where
  /-- [2] `hidden_states = self.input_layernorm(hidden_states)`, over all 3,968 columns; the stored gains of a machine layer are 0.  Behind it the code calls `apply_mask_to_padding_states` [3], which changes nothing for one sequence
  without padding -/
  norm : LibNorm L 3968 (mix x o) (mix nx no)
  /-- [4 to 13] the lines of `forward`, head by head -/
  heads : ∀ j h, hs[j]? = some h → LibHead L nx (fun k => c k j) h (T j) (T' j) (f j)
  /-- [14] `output = self.out_proj(output)` -/
  out : ∀ s, s < 1408 → LibRow (outTerms f s hs) (d s)
  /-- [15] `hidden_states = residual + hidden_states` -/
  sum : ∀ s, s < 1408 → LibRow [x s, d s] (y s)

/-- One position of the eleven layers: `embed_tokens`, then attention part and feed-forward part of each layer.  `row`: the machine columns of the vocabulary row of the token; `o l`: the numbers in the 2,560 original columns before part `l`;
`x n l`: the machine columns of the stream before part `l`; `c`: what the convolutions keep; `T l j w n`: the state of value head `w` of key head `j` of attention part `l` after position `n`.

The original columns belong to the language model.  At a token of the machine they are 0.  At a word they hold the numbers that the vocabulary row of the word has there; in the eleven layers only the norms see them, and the theorem on the
chat holds for all such numbers up to `2 ^ 16` in size. -/
structure LibAt (L : Lib) (row : Col) (o : ℕ → ℕ → ℚ) (x : ℕ → ℕ → Col) (c : Cache) (T : States) (n : ℕ) : Prop where
  /-- [1] `inputs_embeds = self.embed_tokens(input_ids)`: a stored row -/
  emb : ∀ s, s < 1408 → x n 1 s = row s
  /-- [16 to 21] the second half of a layer -/
  ff : ∀ l, 1 ≤ l → l < 23 → l % 2 = 0 → LibFF L (ff l) (o l) (x n l) (x n (l + 1))
  /-- [2 to 15] the first half of a layer -/
  att : ∀ l, l < 23 → l % 2 = 1 → LibAtt L (hd l) (o l) (x n l) (x n (l + 1)) (fun k => c (n - k) l) (fun j w => T l j w (n - 1)) (fun j w => T l j w n)

/-- The scores of the 478,656 rows when the machine columns behind the eleventh layer are `y`: the original layers [22], `hidden_states = self.norm(hidden_states)` [23], and `logits = self.lm_head(hidden_states)` [24], whose rows are those
of the embedding table. -/
def LibScores (L : Lib) {txt : ℕ → ℕ} (W : TailQ txt) (y : Col) (sc : ℕ → ℚ) : Prop :=
  ∃ x n, LibAllGo L W.layers (behindQ y) x ∧ LibNormG L 3968 W.out.gain x n ∧ ∀ r, r < 478656 → LibRow (prods (W.out.row r) n) (sc r)

/-- **A run of the published model computed by a library**, up to position `N`, which is at most that of the run's last token of the machine (behind the end token stands a word of the text again; for that see `ChatRuns`).  `ids n`: the number of
the token at position `n`; `x`, `c`, `T`: streams, remembered numbers and states, as in `LibAt`.  Behind the eleven layers stand the 32 original layers, the last norm and the head (`W`), which give the scores. -/
structure LibRuns (L : Lib) {txt : ℕ → ℕ} (W : TailQ txt) (Sm : Sampler) (N : ℕ) (ids : ℕ → ℕ) (x : ℕ → ℕ → Col) (c : Cache) (T : States) : Prop where
  /-- [1 to 21] every position, from the start token on.  The vocabulary row of a token of the machine is 0 in the original columns, and no machine layer writes there -/
  at' : ∀ n, 3 ≤ n → n ≤ N → LibAt L (rowCol txt (ids n)) (fun _ _ => 0) x c T n
  /-- [22 to 24] the scores behind position `n`, and [25] the choice: the next token is one that the sampler can take from them, at any temperature up to 60, or one with the greatest score (`do_sample=False`).  The lines of the
  sampler stand in `LibSampler` -/
  next : ∀ n, 3 ≤ n → n < N → ∃ sc, LibScores L W (withText (x n 23)) sc ∧ CanTake Sm 478656 60 sc (ids (n + 1))
\end{lstlisting}

The choice of the token. \texttt{round32} is rounding to the 32-bit format with its lower end, so that here nothing is assumed about the range.

\begin{lstlisting}[style=lean]
/-- **What a library multiplies with to divide by `d`**, a number that is the same for all tokens: the true inverse, when it divides, so that only the quotient is rounded; or the inverse rounded to 32 bits. -/
def Over32 (d c : ℚ) : Prop := c = 1 / d ∨ c = round32 (1 / d)

/-- **The lines that make the arguments of the exponential**, in the order of the published code: first the division by the temperature, then the difference to the greatest.  `y`: the scores of `V` tokens; `θ`: the temperature;
`c` stands for 1 divided by it; `z`: the divided scores; `g`: the greatest of them; `a`: the arguments. -/
structure ArgLines (V : ℕ) (θ : ℚ) (y a : ℕ → ℚ) (c : ℚ) (z : ℕ → ℚ) (g : ℚ) : Prop where
  /-- `self.temperature`, a number of the program, goes to 32 bits; the division by it is the same for all tokens … -/
  inv : Over32 (round32 θ) c
  /-- … `scores / self.temperature` -/
  divided : ∀ t, t < V → z t = round32 (y t * c)
  /-- the softmax looks for the greatest number … -/
  top : Greatest V z g
  /-- … and takes it away from every one -/
  diff : ∀ t, t < V → a t = round32 (z t - g)

/-- **The last lines of the softmax**: `s` is the sum of the `V` numbers `e t`, in any order, and every one of them is divided by it, or multiplied with its rounded inverse.  Were `s` 0, nothing would be said about the results. -/
def LibShare (V : ℕ) (e p : ℕ → ℚ) : Prop := ∃ s, Sum32 (Lim Op32) ((List.range V).map e) s ∧ (s ≠ 0 → ∃ c, Over32 s c ∧ ∀ t, t < V → p t = round32 (e t * c))

/-- **A sampler as a library computes it**, for `V` tokens and temperatures up to `T0`: the arguments, the exponential, and the division by the sum.  Three things are assumed about the exponential, and each can be tested for every
32-bit number. -/
structure LibSampler (V : ℕ) (T0 : ℚ) (S : Sampler) : Prop where
  arg : ∀ θ y, Temp T0 θ → Modest V y → LibArg V θ y (S.arg θ y)
  exp_zero : S.exp 0 = 1
  exp_unit : ∀ x, x ≤ 0 → 0 ≤ S.exp x ∧ S.exp x ≤ 1
  exp_under : ∀ x, x ≤ -128 → S.exp x = 0
  share : ∀ e, (∀ t, t < V → 0 ≤ e t ∧ e t ≤ 1) → LibShare V e (S.norm e)

/-- **A token that can be taken** from the scores `z`: one with a probability other than 0 at some temperature of the claim, or, in greedy decoding, one with the largest score.
(Restricting the choice to the most likely tokens, as top-k and top-p do, only removes tokens and keeps the most likely one.)

That a token with the probability 0 is never drawn is assumed of the drawing.  It is not strictly true everywhere: PyTorch on an ordinary processor can draw one when its random number is exactly 0, which has a chance of one in
`2 ^ 53` for each of the 478,656 rows of the vocabulary, so about one token in 20 billion drawn. -/
def CanTake (S : Sampler) (V : ℕ) (T0 : ℚ) (z : ℕ → ℚ) (t : ℕ) : Prop :=
  t < V ∧ ((∃ θ, Temp T0 θ ∧ S.probs θ z t ≠ 0) ∨ ∀ u, u < V → z u ≤ z t)
\end{lstlisting}

The theorem for the steps of a run. The names in it:
\begin{itemize}\setlength{\itemsep}{1pt}
\item \texttt{ids} and \texttt{N}: the number of the token at each position, and the last position that has been computed. The theorem describes a real run only for \texttt{N} up to the position of the last token of the processor in this run: behind the end token stands a new line, a token of the ordinary text, where the original columns are not 0. The start token stands at position 3, and \texttt{idOf} gives the number of a token of the processor.
\item \texttt{TailQ}: the 32 original layers, the last norm and the output head, with the stored numbers that the proof needs in the processor's columns and any numbers elsewhere.
\item \texttt{Before3}: what the convolutions carry over from the three positions before the start token is free of rounding error.
\item \texttt{StartsFrom}: the recurrent state holds the program, the memories and the registers of the machine state \texttt{s0}, and a tool call before the start has at most 80 tokens.
\item \texttt{Shows}: an official state and a machine state have the same registers, memories and program counter, and the packed program is that of the official memory (nothing is asked for the words of \texttt{Own}). The official state is in machine mode, without interrupts, and its trap vector lies outside the code memory.
\item \texttt{OfficialStep}: one step of the function \texttt{try\_step} of the official model.
\item \texttt{inside} and \texttt{NoPriv}: the program counter lies in the code memory, the word to be executed is not \op{mret} or \op{wfi}, and it does not load from \texttt{0x8800} to \texttt{0x8FFF}. The other exclusions of Appendix~\ref{app:instructions} need no condition here. At a system call, a counter register, an instruction of the author's own or a word with the operation code \texttt{0x0F} that is no fence the official model raises an exception, and behind the last word it runs on. In each case its program counter leaves the code memory, and the steps end there.
\item \texttt{Records} and \texttt{Said}: the tokens of the first $i$ instructions, for each $i$, and the machine state behind them.
\item \texttt{HoldsRun}: the recurrent state holds a machine state after an instruction, with the program counter as in Theorem~\ref{thm:main}.
\end{itemize}

\begin{lstlisting}[style=lean]
variable {L : Lib} {txt : ℕ → ℕ} {W : TailQ txt} {Sm : Sampler} (sampler : LibSampler 478656 60 Sm) {N : ℕ} {ids : ℕ → ℕ} {x : ℕ → ℕ → Col} {c : Cache} {F : States}
  (run : LibRuns L W Sm N ids x c F) {xe : ℕ → ℕ → Col} (before : Before3 txt ids xe c) (go : ids 3 = idOf ⟨M.fGO, 0⟩)
  {E : M.Env} {s0 : M.State} (loaded : StartsFrom E s0 F) (ha : s0.anchor < 65536) (hn : s0.n ≤ 63)

theorem library_runs_riscv {o : ℕ → OState} (start : Shows E s0 (o 0)) {k : ℕ} (steps : ∀ i, i < k → OfficialStep (o i) (o (i + 1)))
    (inside : ∀ i, i ≤ k → Step32.isCode (pcOf (o i)) = true) (plain : ∀ i, i < k → NoPriv (o i)) :
    ∃ (l : ℕ → List Tok) (s : ℕ → M.State), Records E s0 k l s ∧
      (∀ i, i ≤ k → Shows E (s i) (o i) ∧ Said E s0 (l i) (s i) ∧ (l i).length ≤ 13 * i) ∧
      (∀ m t, (l k)[m]? = some t → 4 + m ≤ N → ids (4 + m) = idOf t) ∧
      (∀ i, i < k → 3 + (l i).length < N → HoldsRun F (3 + (l i).length) (s i))
\end{lstlisting}

The definitions behind these names. \texttt{M.stepM} is one step of the abstract processor, with its record, and \texttt{Link.run} runs a function of the official model on a state. The records are fixed by the start: there is only one such sequence (\texttt{Records.unique}), and each record has at least one token, which is a theorem as well. What \texttt{Loaded}, \texttt{Kept}, \texttt{RegRows} and \texttt{RamRow} say about single rows of the state is left to the material. A guide there names the main definitions and the order in which to read them, and a program lists all \nDefs{}.

\begin{lstlisting}[style=lean]
/-- One instruction of the machine, from the state `s` to the state `s'`; its tokens are the record of the step.  When the counter of instructions is full (63), a refresh comes first: one token that
names the word index of the instruction again, and then the record of the instruction. -/
inductive OneStep (E : M.Env) (s : M.State) : List Tok → M.State → Prop
  | plain {r : M.Step} {s' : M.State} (h : s.n ≠ 63) (hr : M.stepM E s = some r) (hs : r.next = some s') : OneStep E s r.toks s'
  | refreshed {r : M.Step} {s' : M.State} (h : s.n = 63) (hr : M.stepM E (s.jump s.pc) = some r) (hs : r.next = some s') : OneStep E s (⟨M.fR, s.pc⟩ :: r.toks) s'

/-- **The records of the first `k` instructions** from the state `s0`: `l i` are the tokens that the machine writes for the first `i` instructions, and `s i` is its state behind them.  Before the first
instruction there is no token; every instruction adds its record. -/
structure Records (E : M.Env) (s0 : M.State) (k : ℕ) (l : ℕ → List Tok) (s : ℕ → M.State) : Prop where
  tokens0 : l 0 = []
  state0 : s 0 = s0
  next : ∀ i, i < k → ∃ m, OneStep E (s i) m (s (i + 1)) ∧ l (i + 1) = l i ++ m

/-- there is only one such sequence of records and states -/
theorem Records.unique {E : M.Env} {s0 : M.State} {k : ℕ} {l l' : ℕ → List Tok} {s s' : ℕ → M.State} (h : Records E s0 k l s) (h' : Records E s0 k l' s') :
    ∀ i, i ≤ k → l i = l' i ∧ s i = s' i

/-- `Said E s l s'`: some steps of the machine lead from `s` to `s'` and write the tokens `l`; every instruction is one of the operations covered -/
inductive Said (E : M.Env) (s : M.State) : List Tok → M.State → Prop
  | start : Said E s [] s
  | step {l : List Tok} {t s' : M.State} {r : M.Step} (h : Said E s l t) (hop : M.opOf (E.rom t.pc) ∈ runOps) (hr : M.stepM E t = some r)
      (hn : r.next = some s') : Said E s (l ++ r.toks) s'

/-- four bytes of the official memory at address `a`, the lowest first, are the word `w` -/
def WordAt (o : OState) (a : ℕ) (w : Word) : Prop := ∀ j, j < 4 → o.mem.get? (a + j) = some (BitVec.ofNat 8 (w.toNat / 256 ^ j))

/-- The official state `o` and the machine state `s` with the memories `E` are the same: `o` is a state of machine mode with interrupts off and with the memory map of the
machine (`Good`); registers, program counter, the 32 KB of data memory, the 128 KB of read-only data and the 2 KB of the text buffer are equal; and for each of the 65,536 words of the code memory the
machine has the word that the host stores for it.  Nothing is asked for the words of `Own`. -/
structure Shows (E : M.Env) (s : M.State) (o : OState) : Prop where
  good : Link.Good o
  reg : ∀ r : BitVec 5, Link.xval o r = s.get r.toNat
  pc : pcOf o = codeAddr (s.anchor + s.n)
  ram : ∀ i, i < 8192 → WordAt o (4 * i) (s.ram i)
  drom : ∀ i, i < 32768 → WordAt o (131072 + 4 * i) (E.drom i)
  text : ∀ i, i < 512 → WordAt o (32768 + 4 * i) (E.text i)
  code : ∀ i, i < 65536 → ∃ w, WordAt o (262144 + 4 * i) w ∧ (¬Own w → E.rom i = romWord (codeAddr i) (Step32.decode w))

/-- The official model goes from `o` to `o'` by one step, as in its main loop: the clock may tick or not, then the step function runs.  (Its number `n` is only printed, and the flag
`b` matters only while the processor waits after `wfi`.) -/
def OfficialStep (o o' : OState) : Prop :=
  ∃ o1, (o1 = o ∨ Link.run (tick_clock ()) o = .ok () o1) ∧ ∃ n b r, Link.run (try_step n b) o1 = .ok r o'

/-- What the theorems leave out at every step: the word at the program counter is neither `mret` nor `wfi`, the two privileged instructions that are legal in the official model with this configuration,
and the instruction does not load from the 2 KB behind the text buffer. -/
def NoPriv (o : OState) : Prop := ¬WordAt o (pcOf o).toNat 0x30200073 ∧ ¬WordAt o (pcOf o).toNat 0x10500073 ∧ ¬GapLoad (plainOf o)

/-- What the convolutions remember of the three positions before the start token: for a token there, the exact numbers of its rows; for no token, 0.  They are 16-bit numbers. -/
structure Before3 (txt : ℕ → ℕ) (ids : ℕ → ℕ) (x : ℕ → ℕ → Col) (c : Cache) : Prop where
  before : ∀ n, n < 3 → Silent x n ∨ Early (rowCol txt (ids n)) (x n)
  pre : ∀ n, n < 3 → ¬Silent x n → ids n < 478644
  rows : ∀ n, n < 3 → ∀ l j h, (hd l)[j]? = some h → ∀ t, t < 4 → ∀ r ∈ kind t h, c n l j r = rdot (x n l) r.es ∧ Short (c n l j r)

/-- **The states of the running model at the start**: there are exact states that hold a program, memories and registers (`Loaded`), and the model's states behind position 2 are these, number by number,
up to the small error that a counter may have collected while it was halved (`Kept`).  The states that the loader writes are such states (`published_run_exists`). -/
def StartsFrom (E : M.Env) (s0 : M.State) (F : States) : Prop :=
  ∃ S0 : States, Loaded E s0 S0 ∧ ∀ l, l < 22 → l % 2 = 1 → ∀ j w, Kept l j w (S0 l j w 2) (F l j w 2)

/-- What it means that the attention states after position `n` hold the machine state `s`: the three copies of the registers x1 to x31, the 8,192 words of the data memory in its two
halves, and the program counter as the target of the last jump and the number of instructions since then. -/
structure Holding (S : States) (n : ℕ) (s : M.State) : Prop where
  registers : ∀ p, p < 3 → RegRows (S 9 p 0 n) s.reg
  memory1 : ∀ h, h < 16 → ∀ x, x < 2 → ∀ r, r < 128 → RamRow (S 13 h x n) r (s.ram (ramIdx h x r))
  memory2 : ∀ h, h < 16 → ∀ x, x < 2 → ∀ r, r < 128 → RamRow (S 15 h x n) r (s.ram (ramIdx (16 + h) x r))
  anchor : s.anchor < 65536 ∧ ∀ c, S 1 0 0 n 0 c = bitRow 16 s.anchor c
  count : s.n ≤ 63 ∧ CntRow (S 1 1 0 n) s.n

/-- The states of the running model after position `n` hold the machine state `s`: there are exact states that hold it (`Holding`), and the model's states are these, number by number, up to the small
error that a counter may have collected while it was halved (`Kept`).  `HoldsRun.bits` and `HoldsRun.count` below say what this means for the registers, the data memory and the program counter. -/
def HoldsRun (F : States) (n : ℕ) (s : M.State) : Prop :=
  ∃ S : States, Holding S n s ∧ ∀ l, l < 22 → l % 2 = 1 → ∀ j w, Kept l j w (S l j w n) (F l j w n)
\end{lstlisting}

The theorems for the end of a run. In the first, the step after the $k$ steps is an exception or a jump out of the code memory. \texttt{seq} leaves out the run past the last word, and \texttt{own} the words that Appendix~\ref{app:instructions} leaves out, and the system call, which the second theorem treats; \texttt{refreshOf} is the extra token after 63 instructions without a jump, if it is due. In the second, the next word is a system call, and \texttt{Raised} says that the official model raises its exception for it.

\begin{lstlisting}[style=lean]
/-- **Why a run ends, and with which number.**  The step from `o` to `o'` is the last one of the official model.  Either it raised the exception `f`: then the official model has left the code of `f` in
`mcause` and the address of the instruction in `mepc`, and `c` is the number that the machine has for `f`.  Or it raised no exception and went to an address outside the code memory (a jump or a taken
branch): then `c` is 6. -/
def EndsWith (o o' : OState) (c : ℕ) : Prop :=
  (∃ f : Step32.Fault, Step32.step (plainOf o) = .fault f ∧ Link.val o' .mcause = BitVec.ofNat 32 f.code ∧ Link.val o' .mepc = pcOf o ∧ c = causeOf f) ∨
    (∃ σ', Step32.step (plainOf o) = .next σ' ∧ Link.Rel σ' o' ∧ Step32.isCode (pcOf o') = false ∧ c = 6)

/-- **What the processor does at an environment call.**  Register a7 holds the number of the call and register a0 its argument.  At the number 93, exit, the processor writes its end mark and nothing else;
the exit code stays in a0.  At any other number it writes the fault record with the number 7 and the address of the instruction.  (The call with the number 1 prints a character, and the run goes on
behind it; it is left out here.) -/
def served (a7 pc : Word) : List Tok := if a7 = 93 then [⟨M.fHALT, 0⟩] else faultToks 7 pc

theorem library_ends_riscv {o : ℕ → OState} (start : Shows E s0 (o 0)) {k : ℕ} (steps : ∀ i, i < k → OfficialStep (o i) (o (i + 1)))
    (inside : ∀ i, i ≤ k → Step32.isCode (pcOf (o i)) = true) (plain : ∀ i, i ≤ k → NoPriv (o i))
    {o' : OState} (last : OfficialStep (o k) o') (out : Step32.isCode (pcOf o') = false) (seq : pcOf o' ≠ pcOf (o k) + 4)
    (own : ∀ w, WordAt (o k) (pcOf (o k)).toNat w → ¬Own w ∧ w ≠ 0x00000073#32) :
    ∃ (l : ℕ → List Tok) (s : ℕ → M.State) (c : ℕ), Records E s0 k l s ∧ (∀ i, i ≤ k → Shows E (s i) (o i)) ∧ EndsWith (o k) o' c ∧
      (∀ m t, (l k ++ refreshOf (s k) ++ faultToks c (pcOf (o k)))[m]? = some t → 4 + m ≤ N → ids (4 + m) = idOf t) ∧
      ∀ i, i ≤ k → 3 + (l i).length < N → HoldsRun F (3 + (l i).length) (s i)

theorem library_serves_riscv {o : ℕ → OState} (start : Shows E s0 (o 0)) {k : ℕ} (steps : ∀ i, i < k → OfficialStep (o i) (o (i + 1)))
    (inside : ∀ i, i ≤ k → Step32.isCode (pcOf (o i)) = true) (plain : ∀ i, i < k → NoPriv (o i))
    (call : WordAt (o k) (pcOf (o k)).toNat 0x00000073#32) (number : Link.xval (o k) 17 ≠ 1) {o' : OState} (last : OfficialStep (o k) o') :
    Raised (o k) o' ∧ ∃ (l : ℕ → List Tok) (s : ℕ → M.State), Records E s0 k l s ∧ (∀ i, i ≤ k → Shows E (s i) (o i)) ∧
      (∀ m t, (l k ++ refreshOf (s k) ++ served (Link.xval (o k) 17) (pcOf (o k)))[m]? = some t → 4 + m ≤ N → ids (4 + m) = idOf t) ∧
      ∀ i, i ≤ k → 3 + (l i).length < N → HoldsRun F (3 + (l i).length) (s i)
\end{lstlisting}

All hypotheses can hold at once. This theorem starts the official model, writes any program with any memory and registers into its state, and gives a run of the language model, of any length as long as the program runs, that meets all of them. Of the text buffer only the 80 rows of a tool call may be filled, and nothing stands before the start token. That there is a library as the first theorem assumes it is \texttt{lib\_exists}.

\begin{lstlisting}[style=lean]
/-- **Nothing of this is empty.**  Take any program with any memories, any registers and any first address in the code memory (`σ`), and any library.  The official model starts up, and the program is written into its state.  Then all
hypotheses of the theorems hold at the same time: 32 original layers, a sampler that a library can compute, states that hold the same program, memories and registers, and a run of the library of any length, as long as
the program runs.
One thing is asked of the memory: the rows 0 and 81 to 127 of the text buffer are 0, as the host keeps them (`RowsEmpty`).
The run that the proof builds is one that a plain processor makes: every sum goes from left to right, one product after the other, and every addition is rounded to the nearest 32-bit number, ties to even (`sumLeft`); so is every
single product, quotient and difference (`lim32`; a result above the range of the format would become 0).  A library with the functions of `Lib` exists too (`lib_exists`); the one in the proof has simple functions, `max y 0` for the SiLU and steps for the others. -/
theorem library_run_exists (L : Lib) (txt : ℕ → ℕ) (σ : Step32.State) (pc : goodTarget σ.pc = true) (rows : RowsEmpty σ) {o : OState} (full : Link.Full o) (out : Link.VectorOut o) :
    ∃ o0, Link.run Link.officialBoot o = .ok () o0 ∧
      ∃ (E : M.Env) (s0 : M.State) (W : TailQ txt) (Sm : Sampler) (ids : ℕ → ℕ) (x xe : ℕ → ℕ → Col) (c : Cache) (F : States), Shows E s0 (Link.load σ o0) ∧ s0.anchor < 65536 ∧ s0.n ≤ 63 ∧
        W.layers.length = 32 ∧ LibSampler 478656 60 Sm ∧ (∀ N, LibRuns L W Sm N ids x c F) ∧ Before3 txt ids xe c ∧ ids 3 = idOf ⟨M.fGO, 0⟩ ∧ StartsFrom E s0 F
\end{lstlisting}

The theorem of Appendix~\ref{app:sha}. \texttt{sha256} is written down from the standard, \texttt{pad} is its padding, and \texttt{numbers} reads the numbers in a text of records.

\begin{lstlisting}[style=lean]
/-- **The start of the program for the message `m`**: the program stands in the code memory and the constants in the read-only data, the first 64 bytes of the memory are the padded message, and the
program counter points to the first word.  Nothing is said about the registers and the other memory. -/
structure Starts (m : List Byte) (s : State) : Prop where
  pc : s.pc = 0x40000
  code : ∀ i w, program[i]? = some w → s.load32 (BitVec.ofNat 32 (0x40000 + 4 * i)) = w
  table : ∀ i w, constants[i]? = some w → s.load32 (BitVec.ofNat 32 (0x20000 + 4 * i)) = w
  block : ∀ n, n < 64 → s.mem (BitVec.ofNat 32 n) = (pad m).getD n 0

theorem library_hashes {o : OState} (start : Shows E s0 o) {m : List (BitVec 8)} (hm : m.length ≤ 55) (program : Sha.Starts m (plainOf o)) :
    ∃ w : List Tok, (∀ i t, w[i]? = some t → 4 + i ≤ N → ids (4 + i) = idOf t) ∧ w.length ≤ 61540 ∧ (∃ records, w = records ++ faultToks 1 Sha.stopAt) ∧
      ∃ earlier, numbers w = earlier ++ Sha.sha256 m
\end{lstlisting}

\paragraph{The chat.} First what the processor keeps of a tool call, and the author's chat program, line by line (\texttt{LibAt} is one position of the eleven layers, as above; \texttt{N} is the last position that was computed, and the end mark of an answer, which the program still shows, comes behind it). Then a chat with the official model. In it \texttt{charTok} gives the token of a printed character, \texttt{putText} writes the kept text of a call into the text buffer of the official state, \texttt{Returned} goes back behind a system call, and \texttt{resume} goes to the instruction at which the next run begins.

\begin{lstlisting}[style=lean]
/-- What the processor has caught of a tool call: whether a call is open, the number of tokens caught since it was opened, and the rows of the text buffer, each one a number of 128 bits. -/
structure Caught where
  on : Bool
  count : ℕ
  row : ℕ → ℕ

/-- **One token of the text.**  The token that opens a call clears the buffer.  The token that closes it ends the catching.  While a call is open, every other token is counted, and its first 16 bytes `txt q` go into the row with its
number; from the 80th token on always into row 80.  So of a call with more than 80 tokens the program sees the first 79 and, in row 80, the last one; the tokens between them are lost. -/
def Caught.add (txt : ℕ → ℕ) (c : Caught) (q : ℕ) : Caught :=
  if q = qOpen then ⟨true, 0, fun _ => 0⟩
  else if q = qClose then ⟨false, c.count, c.row⟩
  else if c.on = true then ⟨true, c.count + 1, fun r => if r = min (c.count + 1) 80 then txt q % 2 ^ 128 else c.row r⟩
  else c

/-- **The next token**, when the columns behind the eleven layers are `y` and the present token is number `i`.  If the code columns name a token, it is this one.  If they are all 0, the present token must be one of the text (at a
token of the machine the program stops with an error), and the next one is any token of the text: the one with the greatest score of the language model, `torch.argmax(logits[: self.v0])`, about which nothing is assumed. -/
def ChatNext (y : Col) (i j : ℕ) : Prop :=
  match readCode y with
  | some (f, p) => codeTok f p = some j
  | none => i < 248320 ∧ j < 248320

/-- **A run of the chat program**, as far as position `N`.  The positions 0 to 2 are the last three tokens of the prompt, and the states `T` at position 2 are those that the loader has written.  `ids n` is the number of the token at
position `n`, `x n l` the stream before part `l` of the eleven layers, `c` what the convolutions remember, `T l j w n` the states.  The loop of the program ends at the end of the conversation or at one of its two limits, for the
number of text tokens and for the number of machine tokens; started from the command line it also ends where the emulator that runs beside it expects another token.  `N` is the last position that was computed; the end mark of the
conversation, which the program still shows, comes behind it. -/
structure ChatRuns (L : Lib) (txt : ℕ → ℕ) (N : ℕ) (ids : ℕ → ℕ) (x : ℕ → ℕ → Col) (c : Cache) (T : States) : Prop where
  /-- `nxt = int(torch.argmax(logits[: self.v0]))`: the first token is one of the text, chosen by the language model -/
  first : ids 3 < 248320
  /-- `h = self.cm.embed_tokens(self.g_ids)`, then `h = self.cm.layers[L](h, ...)` for the eleven layers: every token, of the text or of the machine.  In the 2,560 original columns stand some numbers `o l k`: at a word of the language model
  the word's own numbers, which the eleven layers do not change, and at a token of the machine 0.  Only the norms see them, and all that is asked is that none is larger than `2 ^ 16` in size; those of the published file are much smaller -/
  layers : ∀ n, 3 ≤ n → n ≤ N → ∃ o : ℕ → ℕ → ℚ, (∀ l k, |o l k| ≤ 2 ^ 16) ∧ LibAt L (rowCol txt (ids n)) o x c T n
  /-- `nxt = self.circuit_token(hc)`, and behind a token of the text `nxt = ct if ct is not None else int(torch.argmax(logits[: self.v0]))` -/
  next : ∀ n, 3 ≤ n → n < N → ChatNext (x n 23) (ids n) (ids (n + 1))

/-- who is next in a chat with the official model -/
inductive Side
  /-- the language model writes; the official state `o` waits at the instruction where the next run begins, and `c` was caught of the text -/
  | model (o : OState) (c : Caught)
  /-- the official model runs, and it has executed `k` instructions since the last token of the text -/
  | run (o : OState) (c : Caught) (k : ℕ)

/-- **The environment call that prints**: the word at the program counter is `ecall`, and register a7 holds the number 1. -/
def PrintCall (o : OState) : Prop := WordAt o (pcOf o).toNat 0x00000073#32 ∧ Link.xval o 17 = 1

/-- **A chat with the official RISC-V model**, for one answer of the language model.  `OfficialChat txt o0 c0 v t`: from a beginning where the official state `o0` waits, the text `v` was written, and `t` says who is next.  The text has
three authors: the language model; the program, which prints through its host; and the host, which ends every run with a new line.  Registers and memory last from one tool call to the next.  (The chat program begins every answer with
the same parked state again, so they do not last from one answer to the next.)

What the program gets of a tool call is what the processor in the language model keeps of it (`Caught.add`, `Caught.text`): the first 16 bytes of each token, in a row of its own.  There are 80 rows; of a longer call they hold the first 79
tokens and the last one. -/
inductive OfficialChat (txt : ℕ → ℕ) (o0 : OState) (c0 : Caught) : List ℕ → Side → Prop
  | begin : OfficialChat txt o0 c0 [] (.model o0 c0)
  /-- the language model writes any token of the text … -/
  | word {v : List ℕ} {o : OState} {c : Caught} {q : ℕ} (h : OfficialChat txt o0 c0 v (.model o c)) (text : q < 248320) (other : q ≠ qClose) : OfficialChat txt o0 c0 (v ++ [q]) (.model o (c.add txt q))
  /-- … or the one that closes a tool call: then the host puts the text of the call into the text buffer, and the program runs -/
  | close {v : List ℕ} {o : OState} {c : Caught} (h : OfficialChat txt o0 c0 v (.model o c)) :
      OfficialChat txt o0 c0 (v ++ [qClose]) (.run (putText (c.add txt qClose).text o) (c.add txt qClose) 0)
  /-- one step of the official model -/
  | step {v : List ℕ} {o o' : OState} {c : Caught} {k : ℕ} (h : OfficialChat txt o0 c0 v (.run o c k)) (e : OfficialStep o o') (inside : Step32.isCode (pcOf o') = true) : OfficialChat txt o0 c0 v (.run o' c (k + 1))
  /-- the program prints: the official model raises the exception of the call, the host writes the character that the lowest nine bits of register a0 name, one of the 256 bytes or of four marks, and returns to the next instruction.  (A
  number from 260 to 511 names no character; there the chat program stops with an error.) -/
  | print {v : List ℕ} {o t o' : OState} {c : Caught} {k : ℕ} (h : OfficialChat txt o0 c0 v (.run o c k)) (call : PrintCall o) (e : OfficialStep o t) (back : Returned t o')
      (char : (Link.xval o 10).toNat % 512 < 260) : OfficialChat txt o0 c0 (v ++ [charTok ((Link.xval o 10).toNat % 512)]) (.run o' c 0)
  /-- the run ends, with any other exception or a jump out of the code memory: the host writes a new line, and the next run will begin at the next instruction, with registers and memory as before this one -/
  | stop {v : List ℕ} {o t : OState} {c : Caught} {k : ℕ} (h : OfficialChat txt o0 c0 v (.run o c k)) (other : ¬PrintCall o) (e : OfficialStep o t) (out : Step32.isCode (pcOf t) = false) :
      OfficialChat txt o0 c0 (v ++ [charTok 10]) (.model (resume o) c)

/-- **The text of a chat as far as position `N`**: its tokens from position 3 on, without the tokens of the machine.  This is what the chat program shows; at the end of an answer it also shows the end mark, which is not computed
any more. -/
def visible (ids : ℕ → ℕ) (N : ℕ) : List ℕ := ((List.range (N - 2)).map fun i => ids (i + 3)).filter isWord

/-- the number of tokens that the machine has written at the end of `w`, behind the last token of the text -/
def trailing (w : List ℕ) : ℕ := (w.reverse.takeWhile fun q => !isWord q).length

/-- **Every token is accounted for**, as far as position `N`.  When the language model is next, the last token is a word of the text: the machine is silent.  When a run is going, and the official model has executed `k` instructions since the
last token of the text, the machine has written at most `13 (k + 1) + 1` tokens since then: the start token, up to 13 for each instruction, and up to 13 for the one where it is. -/
def Side.KeepsPace (ids : ℕ → ℕ) (N : ℕ) : Side → Prop
  | .model _ _ => ids N < 248320
  | .run _ _ k => trailing ((List.range (N - 2)).map fun i => ids (i + 3)) ≤ 13 * (k + 1) + 1

/-- The instruction words that mean something to the machine or to its host but are illegal in the official model with this configuration: the machine's own
operations on long numbers (opcodes 0x0B and 0x2B), the words of opcode 0x0F other than `fence` and `fence.i` (cache instructions and reserved words), and the instructions on control
registers (opcode 0x73). -/
def Own (w : Word) : Prop :=
  Step32.opcode w = 0x0B ∨ Step32.opcode w = 0x2B ∨ (Step32.opcode w = 0x0F ∧ Step32.funct3 w ≠ 0 ∧ Step32.funct3 w ≠ 1) ∨ (Step32.opcode w = 0x73 ∧ Step32.funct3 w ≠ 0)
instance (w : Word) : Decidable (Own w) := by unfold Own; infer_instance

/-- **What is asked of the code**: no word of the code memory, executed or not, is one that the theorems leave out.  These are the words of `Own` (the machine's own instructions for long numbers, the instructions on control registers, and the
words with the operation code 0x0F that are neither `fence` nor `fence.i`), and the two words `mret` and `wfi`. -/
def PlainCode (o : OState) : Prop := ∀ i, i < 65536 → ∀ w, WordAt o (262144 + 4 * i) w → ¬Own w ∧ w ≠ 0x30200073#32 ∧ w ≠ 0x10500073#32

/-- **What is asked of a run**, at every instruction that it reaches: the instruction does not load from the 2 KB behind the text buffer, and it does not stand in the last word of the code memory. -/
def Keeps (o : OState) : Prop := ¬GapLoad (plainOf o) ∧ pcOf o ≠ 0x7FFFC#32
\end{lstlisting}

Theorem~\ref{thm:chat}, and that the text can be no other. \texttt{ChatStarts} says that in the recurrent state the processor waits in the machine state \texttt{s0}, as it does behind the loader, \texttt{shut} that no call is open, and \texttt{<+:} means ``is the beginning of''. The third theorem asks nothing of what the program does, as long as no fault stands among the tokens, for a code memory whose last word is no instruction (\texttt{LastEmpty}), and the fourth is for the calculator of Section~\ref{sec:programs}; \texttt{HoldsCalculator} says that its 2,734 words stand in the code memory and nothing else. The last one is for one call, 17 + 25: \texttt{calcStart} is the calculator as the loader leaves it, \texttt{callRows} holds the characters of the tokens of the call, and \texttt{callAnswer} is 42 in its frame.

\begin{lstlisting}[style=lean]
variable {L : Lib} {txt : ℕ → ℕ} {N : ℕ} {ids : ℕ → ℕ} {x : ℕ → ℕ → Col} {c : Cache} {F : States} (run : ChatRuns L txt N ids x c F) (open3 : ids 3 ≠ qClose)
  {E : M.Env} {s0 : M.State} {c0 : Caught} (loaded : ChatStarts E s0 c0 F) (shut : c0.on = false) (h3 : 3 ≤ N) {o0 : OState} (start : Shows E s0 o0) (inside : Step32.isCode (pcOf o0) = true)
  (code : PlainCode o0) (keeps : ∀ v o c k, OfficialChat txt o0 c0 v (.run o c k) → v <+: visible ids N → Keeps o)

theorem chat_serves_riscv : ∃ side, OfficialChat txt o0 c0 (visible ids N) side ∧ side.KeepsPace ids N

theorem chat_serves_only {v : List ℕ} {side : Side} (h : OfficialChat txt o0 c0 v side) :
    visible ids N <+: v ∨ v <+: visible ids N ∨ ∃ v' o c q q', OfficialChat txt o0 c0 v' (.model o c) ∧ q ≠ q' ∧ v' ++ [q] <+: visible ids N ∧ v' ++ [q'] <+: v

/-- **The eight tokens that report a fault.**  The record of a fault begins with one of them; its number `c`, from 0 to 7, is the cause.  (Every family of the machine's tokens has its own range of numbers; this one has eight.)
A fault stands in the list of tokens, not in the text that the user sees: the chat program shows only the tokens of the text, and the run ends with a new line, as at a normal end. -/
def FaultTok (q : ℕ) : Prop := ∃ c, c < 8 ∧ q = idOf ⟨M.fFLT, c⟩

theorem chat_serves_faultless (run : ChatRuns L txt N ids x c F) (open3 : ids 3 ≠ qClose) {E : M.Env} {s0 : M.State} {c0 : Caught} (loaded : ChatStarts E s0 c0 F) (shut : c0.on = false) (h3 : 3 ≤ N)
    {o0 : OState} (start : Shows E s0 o0) (inside : Step32.isCode (pcOf o0) = true) (code : PlainCode o0) (last : LastEmpty o0) (faultless : ∀ n, 3 ≤ n → n ≤ N → ¬FaultTok (ids n)) :
    ∃ side, OfficialChat txt o0 c0 (visible ids N) side ∧ side.KeepsPace ids N

theorem calculator_serves_riscv {L : Lib} {txt : ℕ → ℕ} {N : ℕ} {ids : ℕ → ℕ} {x : ℕ → ℕ → Col} {c : Cache} {F : States} (run : ChatRuns L txt N ids x c F) (open3 : ids 3 ≠ qClose) {E : M.Env} {s0 : M.State} {c0 : Caught}
    (loaded : ChatStarts E s0 c0 F) (shut : c0.on = false) (h3 : 3 ≤ N) {o0 : OState} (start : Shows E s0 o0) (inside : Step32.isCode (pcOf o0) = true) (image : HoldsCalculator o0)
    (faultless : ∀ n, 3 ≤ n → n ≤ N → ¬FaultTok (ids n)) : ∃ side, OfficialChat txt o0 c0 (visible ids N) side ∧ side.KeepsPace ids N

/-- **17 + 25 = 42, in every chat.**  Let the chat program run with the calculator as its loader leaves it (`calcStart`: registers, memories and the place where the calculator waits).  The language model may write what it likes; only its first
token does not close a tool call.  If the first tool call of its answer is the call `17 + 25` (the characters of its tokens `qs` are those of `Calc.callRows`), then behind this call the user reads 42 in the frame of the answer and a new line,
whatever comes before and behind.  Or the calculator is still at work: then the text has the beginning of this answer, and since the call was closed the processor has written at most 33,900 tokens. -/
theorem calculator_call_serves {L : Lib} {txt : ℕ → ℕ} {N : ℕ} {ids : ℕ → ℕ} {x : ℕ → ℕ → Col} {c : Cache} {F : States} (run : ChatRuns L txt N ids x c F) (open3 : ids 3 ≠ qClose) {E : M.Env} {s0 : M.State} (loaded : ChatStarts E s0 Caught.nothing F)
    (h3 : 3 ≤ N) (start : Same E s0 calcStart) {v qs rest : List ℕ} (text : visible ids N = v ++ [qOpen] ++ qs ++ [qClose] ++ rest) (first : qClose ∉ v) (free : ∀ q ∈ qs, q ≠ qOpen ∧ q ≠ qClose)
    (call : qs.map (fun q => txt q % 2 ^ 128) = Calc.callRows) :
    Calc.callAnswer.map charTok ++ [charTok 10] <+: rest ∨
      (rest <+: Calc.callAnswer.map charTok ++ [charTok 10] ∧ sinceCall ((List.range (N - 2)).map fun i => ids (i + 3)) ≤ 33900)
\end{lstlisting}

\paragraph{The sum.} Characters are numbers here: 43 is the plus sign, 48 to 57 are the digits, 60 and 62 the signs \texttt{<} and \texttt{>}. \texttt{tokenChars} gives the characters that the processor keeps of a token. The last four theorems together are Theorem~\ref{thm:sum}: what the answer is (\texttt{reply\_right}); that behind a call the whole answer stands, or its beginning while the run goes on, and how many tokens the processor needs for it at most (\texttt{sum\_serves}); that these are fewer than 60,000 if the processor keeps at most 450 bytes of the call (\texttt{sum\_total}); and that no fault occurs. \texttt{sinceCall} and \texttt{trailing} count the tokens of the processor since the call was closed and since the last token of the text.

\begin{lstlisting}[style=lean]
/-- what stands in `t` behind the next `n` signs '>' -/
def behind : ℕ → List ℕ → List ℕ
  | 0, t => t
  | n + 1, t => behind n ((t.dropWhile (· ≠ 62)).drop 1)

/-- **The expression of a call** with the text `t`: what stands behind the second '>' up to the next '<', if there is one -/
def expression (t : List ℕ) : Option (List ℕ) := if 60 ∈ behind 2 t then some ((behind 2 t).takeWhile (· ≠ 60)) else none

/-- the number that a list of digits stands for, the highest digit first -/
def value (ds : List ℕ) : ℕ := Nat.ofDigits 10 ds.reverse

/-- a number as it stands in an expression: its digits, and blanks before and behind them -/
structure Term where
  left : List ℕ
  digits : List ℕ
  right : List ℕ

/-- a blank or a line end -/
def Blank (c : ℕ) : Prop := c = 32 ∨ c = 10

structure Term.Ok (a : Term) : Prop where
  left : ∀ c ∈ a.left, Blank c
  some : a.digits ≠ []
  digits : ∀ d ∈ a.digits, d < 10
  right : ∀ c ∈ a.right, Blank c

/-- the characters of a number -/
def Term.text (a : Term) : List ℕ := a.left ++ a.digits.map (48 + ·) ++ a.right

/-- **A plain sum**: `t` is the text of one or more numbers with plus signs between them, and `v` is the sum of these numbers. -/
def IsSum (t : List ℕ) (v : ℕ) : Prop :=
  ∃ (a : Term) (as : List Term), (∀ b ∈ a :: as, b.Ok) ∧ t = a.text ++ as.flatMap (fun b => 43 :: b.text) ∧ v = ((a :: as).map fun b => value b.digits).sum

/-- the decimal digits of `v` as characters, the highest first -/
def decimal (v : ℕ) : List ℕ := if v = 0 then [48] else (Nat.digits 10 v).reverse.map (48 + ·)

/-- what is printed around the result: the author's calculator prints the same, line end, <tool_response>, line end, the result, line end, </tool_response>, line end, <think>, two line ends, </think>, line end -/
def frame (s : List ℕ) : List ℕ := [10, 256, 10] ++ s ++ [10, 257, 10, 258, 10, 10, 259, 10]

/-- **The characters of a token**: its first 16 bytes, as far as they are not 0.  `txt q` gives them as one number, the first byte lowest. -/
def tokenChars (txt : ℕ → ℕ) (q : ℕ) : List ℕ := ((List.range 16).map fun j => txt q / 256 ^ j % 256).filter (· ≠ 0)

/-- **The number of tokens that the processor has written since the last tool call was closed** in `w` -/
def sinceCall (w : List ℕ) : ℕ := (w.reverse.takeWhile fun q => q != qClose).countP fun q => !isWord q

/-- what the user reads behind a closed call whose tokens make the text `t`: the answer in its frame, and the new line that ends the run -/
def replyTo (t : List ℕ) : List ℕ := (Adder.answer t).map charTok ++ [charTok 10]

/-- **Never a wrong number**: whatever the characters `t` of a call are, the reply holds the right sum, if the expression in them is a plain sum, and "error" if it is none. -/
theorem reply_right (t : List ℕ) : (∃ e v, Adder.expression t = some e ∧ Adder.IsSum e v ∧ replyTo t = (Adder.frame (Adder.decimal v)).map charTok ++ [charTok 10]) ∨
    ((¬∃ e v, Adder.expression t = some e ∧ Adder.IsSum e v) ∧ replyTo t = (Adder.frame (Adder.codes "error")).map charTok ++ [charTok 10])

theorem sum_serves {L : Lib} {txt : ℕ → ℕ} {N : ℕ} {ids : ℕ → ℕ} {x : ℕ → ℕ → Col} {c : Cache} {F : States} (run : ChatRuns L txt N ids x c F) (open3 : ids 3 ≠ qClose) {E : M.Env} {s0 : M.State} {c0 : Caught} (loaded : ChatStarts E s0 c0 F)
    (shut : c0.on = false) (h3 : 3 ≤ N) {o0 : OState} (start : Shows E s0 o0) (waits : pcOf o0 = codeAddr 2) (code : HoldsCode Adder.program o0)
    {v qs rest : List ℕ} (text : visible ids N = v ++ [qOpen] ++ qs ++ [qClose] ++ rest) (free : ∀ q ∈ qs, q ≠ qOpen ∧ q ≠ qClose) (short : qs.length ≤ 80) :
    replyTo (qs.flatMap (tokenChars txt)) <+: rest ∨ (rest <+: replyTo (qs.flatMap (tokenChars txt)) ∧
      sinceCall ((List.range (N - 2)).map fun i => ids (i + 3)) ≤ 3100 + 126 * (qs.flatMap (tokenChars txt)).length)

theorem sum_total {L : Lib} {txt : ℕ → ℕ} {N : ℕ} {ids : ℕ → ℕ} {x : ℕ → ℕ → Col} {c : Cache} {F : States} (run : ChatRuns L txt N ids x c F) (open3 : ids 3 ≠ qClose) {E : M.Env} {s0 : M.State} {c0 : Caught} (loaded : ChatStarts E s0 c0 F)
    (shut : c0.on = false) (h3 : 3 ≤ N) {o0 : OState} (start : Shows E s0 o0) (waits : pcOf o0 = codeAddr 2) (code : HoldsCode Adder.program o0)
    {v qs rest : List ℕ} (text : visible ids N = v ++ [qOpen] ++ qs ++ [qClose] ++ rest) (free : ∀ q ∈ qs, q ≠ qOpen ∧ q ≠ qClose) (short : qs.length ≤ 80) (few : (qs.flatMap (tokenChars txt)).length ≤ 450) :
    replyTo (qs.flatMap (tokenChars txt)) <+: rest ∨ (rest <+: replyTo (qs.flatMap (tokenChars txt)) ∧ sinceCall ((List.range (N - 2)).map fun i => ids (i + 3)) ≤ 59800)

/-- **No fault**: in such a run none stands among the tokens. -/
theorem sum_no_fault {L : Lib} {txt : ℕ → ℕ} {N : ℕ} {ids : ℕ → ℕ} {x : ℕ → ℕ → Col} {c : Cache} {F : States} (run : ChatRuns L txt N ids x c F) (open3 : ids 3 ≠ qClose) {E : M.Env} {s0 : M.State} {c0 : Caught} (loaded : ChatStarts E s0 c0 F)
    (shut : c0.on = false) (h3 : 3 ≤ N) {o0 : OState} (start : Shows E s0 o0) (waits : pcOf o0 = codeAddr 2) (code : HoldsCode Adder.program o0) : ∀ n, 3 ≤ n → n ≤ N → ¬FaultTok (ids n)
\end{lstlisting}

That the hypotheses of these theorems can hold, for chats with tool calls:

\begin{lstlisting}[style=lean]
/-- **The run computes with the whole vocabulary**: `own i k` is the number that the vocabulary row of the token `i` has in the original column `k`, and at every position from 3 on the original columns hold, before every part, the row of the
token that stands there.  `ChatRuns` says less about these columns; so this is asked for where a run is to be shown that is the one of a given file. -/
def WithVocabulary (L : Lib) (txt : ℕ → ℕ) (own : ℕ → ℕ → ℚ) (ids : ℕ → ℕ) (x : ℕ → ℕ → Col) (c : Cache) (T : States) : Prop :=
  ∀ n, 3 ≤ n → LibAt L (rowCol txt (ids n)) (fun _ => own (ids n)) x c T n

/-- **For every program and everything that the language model wants to say there is such a chat.**  Take any program with any memories, any registers and any first address in the code memory (`σ`), any library, any numbers of the vocabulary in
the original columns (`own`, none larger than `2 ^ 16` in size), and any words (`say n` for position `n`; the first one does not close a tool call).  The official model starts up, and the program is written into its state.  Then there are the states that the loader of the chat program writes for the same program, and an endless
sequence of tokens that begins with the first word.  If no word of the code memory is left out, then this sequence is a run of the chat program, in which the language model says its words wherever it is its turn, as far as any position `N` up
to which no run of the program does what the theorem leaves out, and it prints only characters that have a token. -/
theorem chat_run_exists (L : Lib) (txt say : ℕ → ℕ) (own : ℕ → ℕ → ℚ) (small : ∀ i k, |own i k| ≤ 2 ^ 16) (hsay : ∀ n, say n < 248320) (say3 : say 3 ≠ qClose) (σ : Step32.State) (pc : goodTarget σ.pc = true) {o : OState} (full : Link.Full o) (out : Link.VectorOut o) :
    ∃ o0, Link.run Link.officialBoot o = .ok () o0 ∧
      ∃ (E : M.Env) (s0 : M.State) (ids : ℕ → ℕ) (x : ℕ → ℕ → Col) (c : Cache) (F : States), Shows E s0 (Link.load σ o0) ∧ Step32.isCode (pcOf (Link.load σ o0)) = true ∧ ChatStarts E s0 Caught.nothing F ∧ ids 3 = say 3 ∧
        WithVocabulary L txt own ids x c F ∧ (PlainCode (Link.load σ o0) → ∀ N, (∀ v o c k, OfficialChat txt (Link.load σ o0) Caught.nothing v (.run o c k) → v <+: visible ids N → Keeps o ∧ Printable o) →
          ChatRuns L txt N ids x c F ∧ ∀ n, 3 ≤ n → n < N → Quiet (x n 23) → ids (n + 1) = say (n + 1))

/-- **A real call through the calculator.**  For every library and every vocabulary (`own`: its numbers in the original columns): let `qs` be the 28 tokens of the call `17 + 25`, as the language model writes it; `txt q`, the characters of the
token `q`, are those of `Calc.callRows`.  Then there is a run of the chat program, with the calculator in its states, as the loader leaves it (`calcStart`), in which the language model writes this call, and the user reads behind it 42, in
the frame of the answer, and a new line.  All conditions of `calculator_serves_riscv` and of `calculator_call_serves` hold for this run: above all, no fault stands among its tokens. -/
theorem calculator_call_exists (L : Lib) (txt : ℕ → ℕ) (own : ℕ → ℕ → ℚ) (small : ∀ i k, |own i k| ≤ 2 ^ 16) (qs : List ℕ) (words : ∀ q ∈ qs, q < 248320 ∧ q ≠ qOpen ∧ q ≠ qClose) (call : qs.map (fun q => txt q % 2 ^ 128) = Calc.callRows) :
    ∃ (o0 : OState) (E : M.Env) (s0 : M.State) (ids : ℕ → ℕ) (x : ℕ → ℕ → Col) (c : Cache) (F : States) (N : ℕ), ChatRuns L txt N ids x c F ∧ WithVocabulary L txt own ids x c F ∧ ids 3 ≠ qClose ∧ ChatStarts E s0 Caught.nothing F ∧ 3 ≤ N ∧ Shows E s0 o0 ∧
      Same E s0 calcStart ∧ Step32.isCode (pcOf o0) = true ∧ HoldsCalculator o0 ∧ (∀ n, 3 ≤ n → n ≤ N → ¬FaultTok (ids n)) ∧ visible ids N = [qOpen] ++ qs ++ [qClose] ++ Calc.callAnswer.map charTok ++ [charTok 10]

/-- **One tool call, from its first token to the last character of the answer.**  For every library, every vocabulary (`own`: its numbers in the original columns) and every tokens `qs` of a call, at most 80, there is a run of the chat program
in which the user reads the call and behind it the whole reply of the program that adds.  All conditions of `chat_serves_faultless` and of `sum_serves` hold for it. -/
theorem sum_once (L : Lib) (txt : ℕ → ℕ) (own : ℕ → ℕ → ℚ) (small : ∀ i k, |own i k| ≤ 2 ^ 16) (qs : List ℕ) (words : ∀ q ∈ qs, q < 248320 ∧ q ≠ qOpen ∧ q ≠ qClose) (short : qs.length ≤ 80) :
    ∃ (o0 : OState) (E : M.Env) (s0 : M.State) (ids : ℕ → ℕ) (x : ℕ → ℕ → Col) (c : Cache) (F : States) (N : ℕ), ChatRuns L txt N ids x c F ∧ WithVocabulary L txt own ids x c F ∧ ids 3 ≠ qClose ∧ ChatStarts E s0 Caught.nothing F ∧ 3 ≤ N ∧
      (Shows E s0 o0 ∧ pcOf o0 = codeAddr 2 ∧ HoldsCode Adder.program o0 ∧ PlainCode o0 ∧ LastEmpty o0) ∧ (∀ n, 3 ≤ n → n ≤ N → ¬FaultTok (ids n)) ∧
      visible ids N = [qOpen] ++ qs ++ [qClose] ++ replyTo (qs.flatMap (tokenChars txt))
\end{lstlisting}
\section{What is covered, exactly}\label{app:instructions}

\paragraph{Instructions.} All 37 base instructions of RV32I that compute, load, store, jump or branch; \op{fence} and \op{fence.i}, which do nothing here (the official decoder accepts \op{fence.i} in every setting); the eight instructions for multiplication and division (M); the three that add a shifted number (from the extension Zba); and \op{ebreak} and illegal words, which end the run with a fault. For division this includes the divisor 0 and the one overflow. Table~\ref{tab:covered} lists them.

\paragraph{Memory.} The official model is set up with four memory regions: 32~KB of working memory from address 0, for loads and stores; a page of 4~KB from \texttt{0x8000}, whose first half is the buffer for the text of a tool call, for loads only; 128~KB of read-only data from \texttt{0x20000}, for loads only; and 256~KB of code from \texttt{0x40000}, for fetching instructions only. There are no interrupts and no other modes than machine mode. As the official start-up leaves it, the extension M is on, loads and stores have no changed privilege, the processor is not waiting, and a fault goes to one address (direct trap mode). A load or a store that is misaligned or outside these memories is a fault in both, with the one exception named below.

\paragraph{The start.} Three things are asked of the start. After a fault the official model goes on at an address that it keeps in a register, the trap vector. This address must lie outside the code memory; the official start-up leaves it as it was, and 0, for example, lies outside. It only fixes what ``the run ends'' means: the processor in the weights has no handler and stops. If a tool call stands before the start token, its text has at most 80 tokens, because the buffer for it has 80 rows, and the rest of the buffer's memory is empty. And the numbers that the convolutions carry over from the three positions before the start token, if there are such positions, must be free of rounding error. In 6{,}464 positions with tokens drawn at random from the ordinary vocabulary we found no rounding error (Table~\ref{tab:hypotheses}).

\paragraph{System calls.} For the official model a system call is an exception, and what happens then is up to the environment. Here the processor serves the call itself. Number 93 ends the program: the model writes the end token, and the exit code stays in its register. Number 1 prints a character; Theorem~\ref{thm:main} leaves it out, and Theorem~\ref{thm:chat} covers it. The lowest nine bits of register \texttt{a0} name one of the 256 bytes or one of the four marks \texttt{<tool\_response>}, \texttt{</tool\_response>}, \texttt{<think>} and \texttt{</think>}; at a number from 260 to 511 the chat program stops with an error. A system call with any other number is reported as a fault.

\paragraph{Outside.} Printing, in Theorem~\ref{thm:main}. Instructions on control registers: the processor reads the counters and two registers that describe the processor as fixed values, and the official model calls all of these instructions illegal in our setting. The instructions for long numbers that the author added. Two instructions for operating systems, \op{mret} and \op{wfi}, which the processor calls illegal. Words with the operation code \texttt{0x0F} other than the two fences, which the processor skips. Loads from \texttt{0x8800} to \texttt{0x8FFF}: the official model takes only regions of whole pages, 4~KB, but the text buffer has 2~KB, so a load from the empty half of its page succeeds there and is a fault in the processor. A program whose counter runs past the last word of the code memory (Appendix~\ref{app:fault}). 

\paragraph{One difference that is covered.} A jump out of the code memory is reported one step earlier than in the official model, at the jump and not at the next fetch. The statement in Lean says so.

\begin{table}[H]
\centering\footnotesize
\begin{tabular}{@{}P{0.27\linewidth}P{0.67\linewidth}@{}}
\toprule
group & instructions \\
\midrule
constants & \op{lui}, \op{auipc} \\
jumps and branches & \op{jal}, \op{jalr}; \op{beq}, \op{bne}, \op{blt}, \op{bge}, \op{bltu}, \op{bgeu} \\
memory & \op{lb}, \op{lh}, \op{lw}, \op{lbu}, \op{lhu}; \op{sb}, \op{sh}, \op{sw} \\
with a constant & \op{addi}, \op{slti}, \op{sltiu}, \op{xori}, \op{ori}, \op{andi}, \op{slli}, \op{srli}, \op{srai} \\
with two registers & \op{add}, \op{sub}, \op{sll}, \op{slt}, \op{sltu}, \op{xor}, \op{srl}, \op{sra}, \op{or}, \op{and} \\
multiplication, division (M) & \op{mul}, \op{mulh}, \op{mulhsu}, \op{mulhu}, \op{div}, \op{divu}, \op{rem}, \op{remu} \\
address arithmetic (Zba) & \op{sh1add}, \op{sh2add}, \op{sh3add} \\
no effect & \op{fence}, \op{fence.i} (operation code \texttt{0x0F} with functions 0 and 1) \\
end of the run & \op{ecall} with any number but 1, \op{ebreak}, and every word that the official model calls illegal, except those of Table~\ref{tab:differences} \\
\bottomrule
\end{tabular}
\caption{The covered instructions.}
\label{tab:covered}
\end{table}

\begin{table}[H]
\centering\footnotesize
\begin{tabular}{@{}P{0.40\linewidth}P{0.27\linewidth}P{0.27\linewidth}@{}}
\toprule
case & official model & processor in the weights \\
\midrule
the program counter runs past \texttt{0x7FFFC} & access fault & goes on at \texttt{0x40000} \\
a jump out of the code memory & fault at the next fetch; the link register is written & fault at the jump; it is not written \\
operation code \texttt{0x0F}, functions 2 to 7 & illegal & no effect \\
operation code \texttt{0x0B}, functions 0 to 4 with the upper seven bits 0, and \texttt{0x2B}, function 0 & illegal & the author's own instructions for long numbers \\
reads of the counter registers, \op{misa}, \op{mhartid} & illegal in our setting & read 0, \texttt{0x40001100}, 0 \\
\op{mret}, \op{wfi} & legal in machine mode & illegal \\
system call (\op{ecall}) & exception, for the environment & served by the processor: number 93 ends the run, number 1 prints a character (covered by Theorem~\ref{thm:chat} only), others are a fault \\
load from the empty half of the text buffer's page, \texttt{0x8800} to \texttt{0x8FFF} & succeeds, since regions are whole pages & access fault \\
\bottomrule
\end{tabular}
\caption{All differences between the official model, in our setting, and the processor. The first line is the missing fault of Appendix~\ref{app:fault}. The others are documented by the author or are not covered (Appendix~\ref{app:instructions}). For the instruction words the list is complete: both decoders were compared on all $2^{32}$ words. In a fault record the processor uses its own numbers for the causes (0 illegal word, 1 \op{ebreak}, 2 and 3 misaligned load and store, 4 and 5 load and store where the memory does not allow them, 6 jump to a bad address, 7 unknown system call); the theorem translates them.}
\label{tab:differences}
\end{table}
\section{What meets the hypotheses}\label{app:hypotheses}

A theorem with a hypothesis that nothing satisfies is true and says nothing. This is not a remote danger. An early version of our own theorem was empty. One of its hypotheses named the next token by its code of 21 bits, and our definition of a token was so wide that two different tokens could have the same code. So the hypothesis asked for two next tokens at once, and nothing could satisfy it. Lean accepted the proof without complaint. We found the mistake while writing down the final statement. Since then every hypothesis must have a theorem or a recorded run of the published model that meets it (Table~\ref{tab:hypotheses}). Hypotheses can also exclude each other. One more theorem says that these do not: for every program, every content of registers and memory (of the text buffer only the 80 rows) and every choice of the functions that Table~\ref{tab:rules} allows there is a run that meets all of them at once (\texttt{library\_run\_exists}, Appendix~\ref{app:statements}). In it nothing stands before the start token. Behind text the condition on the convolutions remains an assumption of Theorem~\ref{thm:main}, and we found no exception to it; Theorem~\ref{thm:chat} does without it. Each of the other theorems has such a partner, too. (That a run ends with a fault or a system call is a condition on the program, and no partner speaks of it.) For the chat it says that for every program that meets the conditions and prints only characters that have a token, every content of registers and memory, all words of the language model and all numbers up to $2^{16}$ that the vocabulary may have in the original columns there is a run of the chat program (\texttt{chat\_run\_exists}). For Theorem~\ref{thm:sum} it is a chat with a tool call and its whole answer (\texttt{sum\_once}). For the calculator it is the call of Figure~\ref{fig:chat} (\texttt{calculator\_call\_exists}).

\begin{table}[H]
\centering\footnotesize
\begin{tabular}{@{}P{0.27\linewidth}P{0.36\linewidth}P{0.31\linewidth}@{}}
\toprule
hypothesis & what meets it, proven & what meets it, observed \\
\midrule
The library computes as in Table~\ref{tab:rules} & there is such a library: one that adds from left to right and rounds every addition to the nearest number & all results of all operations of two recorded runs, 8.4 and 9.6 billion numbers, on two x86 chips and a graphics card; the tests of Appendix~\ref{app:rules} \\
\addlinespace
The recurrent state holds a program, a memory and registers, and a tool call before the start has at most 80 tokens & for every program, memory and register content there is such a state, if at most the 80 rows of a tool call are filled in the text buffer; in exact arithmetic the state after a run is one again & \nLoader{} states written by the author's software and by ours, compared row by row \\
\addlinespace
A run of the model & from every such state there is one of any length, as long as the program runs & a recorded run of the published model beside the exact numbers: \nNetStream{} numbers of the stream and \nNetStates{} of the states, no difference \\
\addlinespace
What the convolutions carry over from the three positions before the start token is free of rounding error & true for empty positions & 6{,}464 positions with random tokens of the ordinary vocabulary, computed from the file: all 138.6 million numbers have at most eight significant bits, and the 2.5 million that were looked at one by one are exact; the text before a recorded run \\
\addlinespace
The original layers and the output side have the stored numbers in the processor's columns & any original layers with these numbers will do, with any finite numbers in their states & \nTail{} numbers of the file compared (Appendix~\ref{app:file}), no difference; eight planted errors, all found \\
\addlinespace
The official model is in a state that matches, with the trap vector outside the code memory & its own start-up reaches one, from any content of the registers with such a trap vector & the translated model, run step by step beside a recorded run and on 1{,}713 programs of a separate AI agent \\
\addlinespace
The steps are covered & this is a condition on the program, not on the model & \nCheckerPrograms{} programs that this agent ran on the published layers \\
\addlinespace
A run of the chat program without a fault (Theorem~\ref{thm:chat}) & for every program that meets the conditions, every content of registers and memory and all words of the language model there is a run of any length; for the program that adds, none has a fault & twelve recorded chats put into the statement, 126{,}417 tokens; the loader's states compared with the ones that the theorem asks for, 3.2 million numbers \\
\bottomrule
\end{tabular}
\caption{The hypotheses of Theorem~\ref{thm:main}, in the last line those of Theorem~\ref{thm:chat}, and what shows that they can be met.}
\label{tab:hypotheses}
\end{table}
\section{The proof in more detail}\label{app:proof}

\subsection{From the file to Lean}\label{app:file}

\paragraph{The stored numbers as data.} The eleven layers hold \nWeights{} numbers that are not zero. All but \nWeightsConst{} of them stand in Lean as data, as the 16-bit patterns of the file with their places. The \nWeightsConst{} others are two constants of the layer type, equal in all layers; the definitions of norms and writes contain them. A program wrote this data from the file. Two other programs, written separately, read the file again and compared: every number is used exactly once, and nothing is left over. They also confirmed three facts that stand in the definitions and not in the data: the norms in front of the eleven layers have no gains, the decay has no scale of its own, and none of the numbers belongs to an original column. The definition of the layers in Lean works on this data alone. It does not mention adders or registers.

\paragraph{Names for the numbers.} To prove something about a million numbers one must know what they are for. The author's compiler is public, and it reproduces the stored layers bit for bit. We wrote its families of units and heads down in Lean, about a hundred, each with a few parameters: this one adds two digits, that one keeps a register. Lean's kernel then compares the families with the stored data, unit by unit and row by row. Of the \nUnits{} units \nUnitsNamed{} compute; the others only empty a column or hand it on to its next value. So a mistake in our description, or in the author's compiler, could not slip into the theorem: the description serves the proof, and the statement is about the data.

\paragraph{The vocabulary and the original layers.} Each of the \nRows{} rows of the vocabulary has \nColumns{} columns for the processor. In Lean they are given by a short definition; Lean printed all 673,947,648 of them, and they equal the file. In the 32 original layers the theorem speaks only about numbers in the processor's columns. A script compared all of these with the file, together with the vocabulary, the last norm and the 1.24 billion places of the eleven layers that belong to original columns: \nTail{} numbers. Among them are the 2,560 original columns of the processor's own tokens; the proof needs them to be 0, and they are. The other numbers of the original layers, above all those of Qwen3.5-4B itself, do not enter: the theorem holds for any values there.

\subsection{Exact arithmetic}

\paragraph{Gates.} Nearly every unit is a gate of one form: a sum of conditions, each 0 or 1, minus their number plus 1. It is 1 when all conditions hold and at most 0 otherwise. A few lemmas about this form, about comparing a number with a threshold and about reading a small table, cover all \nUnits{} units. Whole families then follow for all inputs at once. The adder, for example, cuts its 32-bit numbers into eight digits of four bits and decides for each digit whether it creates a carry or passes one on; a short lemma for each family and an induction over the carries show that the digits it writes are those of the sum.

\paragraph{Multiplication and division.} The product of two 32-bit numbers is a sum of 64 products of digits. The layers add them in columns, and no column sum exceeds 255. The proof follows the columns. Division writes one hexadecimal digit of the quotient per token, by comparing the remainder with fifteen multiples of the divisor at once. The proof shows for each digit that the comparison finds the right one, and then goes over the digits by induction. Signs, the divisor 0 and the overflow are cases of the same theorem.

\paragraph{Memory.} For each kind of head one lemma says what a token does to the table: which row is overwritten, with what, and that nothing else changes. A bit of a written number is often spread over several earlier tokens, because a value is written in pieces. The heads collect the pieces with a convolution over the last four positions, and the lemma shows that they collect exactly the pieces of this record and never those of the one before. At every position every query, every gate and every key that writes is fully on or fully off. This is a theorem too. So ``overwrite a row'' is what the layer does with these inputs, once the tails of its activation functions beyond 128 count as 0, which they are in 32 bits.

\paragraph{The next token.} The last layer chooses among 61 cases, for example ``second piece of a value with three pieces''. Kernel-checked tables show that at every place of every record exactly one case applies. Then the 21 code columns spell the token that the machine writes next.

\paragraph{The run.} An invariant ties the recurrent state to the abstract processor of Section~\ref{sec:theorem}: these rows hold the registers, those the memory, the counters say how far the record has come. The start token establishes it. Each token keeps it, by the pieces above. Induction over the tokens, then over the records, gives the theorem for any number of steps.

\paragraph{The original layers and the head.} At a token of the processor all 2,560 original columns are 0, and one column of the processor holds a 1. In each original layer this column pushes all 4,096 gates of the reading part below $-512$, so this part adds exactly 0, whatever the layer has stored from the text before. The feed-forward part reads only the original columns and adds 0 as well. So the output head sees the 21 code columns alone. The right row agrees with them in all 21 places and gets 21 units; every other row differs in at least one and gets at most 19.

\subsection{Rounding}\label{app:rounding}

With rounding, every stored number, every product and every sum could be a little off, and a million small errors could add up over a long run. They do not, because each step gives the exact number back. Two facts are behind this.

\paragraph{Short numbers heal.} In exact arithmetic all numbers in the stream are \emph{short}, which means that they have at most eight significant bits, so that 16 bits hold them exactly: bits, digits, bytes divided by 256, small whole numbers, the constant $2^{40}$. If an operation is off by less than one part in 600 and its exact result is short, rounding to 16 bits returns the exact result. So norms, and reads from the state, need no exactness, only a small error.

\paragraph{Sums of small multiples are exact.} Take a row whose products are all whole multiples of one power of two, and whose sizes add up to at most $2^{24}$ times this power. Then every partial sum has at most 24 significant bits, and no rounding changes it, in whatever order the library adds. Rows that add ones, halves and small digits are of this kind. For all other rows there is a bound: with $n$ products that are not 0 the error is at most $(1+2^{-23})^n-1$ times the sum of the sizes, and a little more where a product lies below the range. In the rows of the processor $n$ is never more than 979.

\paragraph{Norms.} A norm adds 3{,}968 squares, so by this bound the square of the factor that the code finds can be off by one part in two thousand. The rest of the proof needs only that there is some factor whose square is right up to one part in 4{,}096, and that every result is as near to its number times this factor. The code's own factor need not do, and the true one need not either. One between them does, two thirds of the way from the code's to the true one: its square is off by at most one part in five thousand, and the results are as near.

\paragraph{Writing a row.} The state holds 32-bit numbers, and a written row has to be exact. But the code does not overwrite. It computes the difference between the new and the old number and adds it to the old one. For the new numbers that occur, 0, 128 and $2^{24}$, this gives exactly the new number, and here the last detail of the standard matters. If the old number is $32+3\cdot2^{-18}$ and the new one 128, then the difference and the last sum both lie in the middle between two 32-bit numbers, and the result is 128 only because such numbers go to the even side. (The same detail matters once more where the mark of a counter is rounded to 16 bits.)

\paragraph{The range.} A 32-bit number ends at $2^{128}$, and below $2^{-126}$ it loses digits. In every row of the processor the products are multiples of $2^{-120}$ or of a larger power, and add up to at most $2^{124}$. So no number that matters leaves the range. One thing does happen: after a long tool call the square of a very small counter becomes 0 inside a norm. Next to the other squares, which add up to about $2^{86}$, it is far too small to matter, and the proof allows for it.

\paragraph{To all units.} Both facts need bounds: how large can the numbers in this row get? We proved a range for each of the \nRanges{} values that the columns hold (the \nValues{} that the author's compiler names, and 36 half sums, where a word is read from the two halves of a memory), at every position of every run, and 236 simple relations between them, for example that a product of two digits minus 16 times its upper digit is at most 15. Without these relations the sums of \nFarUnits{} units would seem too large. With them, Lean's kernel checks each of the \nUnits{} units and each row of the \nHeads{} heads.

\paragraph{Numbers that are not short.} There is one exception, inside a layer. Four counters count by halving: after $n$ steps they hold $2^{-n}$. A pair of units turns such a counter into a mark with gates like $128\,(7-2^{-j})$, which 16 bits cannot hold. Both units round, by the same amount, and the two errors cancel in the next sum. In the recurrent state a counter collects a relative error of at most $2^{-19}$ per step; it is reset long before this matters.

\paragraph{The whole run.} Now one induction over the parts of a layer and the positions shows that every number of the stream is the exact one, at every position. Then the scores force the token, the next position starts from the same token as the exact run, and Theorem~\ref{thm:main} follows from its exact form.

\subsection{From one run to a chat}

Theorem~\ref{thm:chat} needs more than Theorem~\ref{thm:main}, because the layers of the processor see every token, the words of the language model too. Three facts carry it.

\paragraph{Text leaves the processor alone.} At a token of the ordinary text the heads that write to the registers, the memory and the program counter are shut. Only a few others write: they note that a tool call is open, count its tokens and keep the first 16 bytes of each (in a long call of the first 79 and the last), and the four counters write their row of constants again. So any text, however long, leaves the processor as it was. A word also has numbers of its own in the 2,560 columns of the original model, and the eleven layers hand them on unchanged. They enter the norms, which add the squares of all 3,968 columns. The theorem allows any numbers up to $2^{16}$ there. Their squares add up to less than $2^{44}$, beside more than $2^{85}$ of the processor's own columns. (In the published file the numbers of a word are at most 0.2 in size.)

\paragraph{A word is like a start token.} For the rounding one needs bounds for every sum, now at every word of the text. There is a short way. Nearly all of the \nValues{} values that the author's compiler names have at a word exactly the value that they would have at a start token put behind it. This is proven for all but about a tenth of them. These are mostly marks of the token itself and of the number of tokens kept, and their bounds are proven separately. So the bounds that were proven for the runs hold for the text as well.

\paragraph{Nothing looks back.} At the first three tokens of an answer the convolutions still see the end of the prompt. No query uses what they see, and every head whose keys or values use it has its write gate shut at these tokens; then the step of the recurrent layer uses neither key nor value. This is why nothing is asked of the prompt.

\paragraph{Long calls.} The number $k$ of tokens in a call is kept as $128/2^k$, and in a very long call this number falls below the range of the formats. It is read in one place only. There two units make each mark ``more than $k$ tokens'': both take the same small number away, one from 896 and one from 768. In 16 bits both results are rounded in the same way, so their difference is exactly 128, and the mark is right however small the number is.

With these facts one induction goes through the whole chat: words, a closing tag, the start token, one record after the other, a printed character, the end token, a new line, and words again.

\subsection{The official model}

The specification of RISC-V International is written in the language Sail \citep{armstrong2019isa,sailriscv}. We translated the modules of release 0.14.1 that this processor needs, unchanged, with Sail's own compiler for 32 bits into \nSailLines{} lines of Lean. Its central function fetches, decodes and executes one instruction, and also handles interrupts, exceptions and address translation. Interrupts and address translation are switched off by its own settings, and of the extensions that add instructions only M and Zba are on. We prove that one step of it, and so any number of steps, equals a plain function of a few pages that can be read beside the manual, for every content of registers and memory and every word of the program except \op{mret}, \op{wfi} and loads from the empty half page. A second proof connects this plain function with the abstract processor whose records the language model writes. It includes the packed form of the program: the proof says for each instruction and each address which word must be stored. In addition we ran the author's own decoder on all $2^{32}$ words. It agrees with the official one except on the operation codes that Appendix~\ref{app:instructions} leaves out. As a test of the translated specification against the official emulator we ran 100,000 random programs on both, 13.3~million steps, and 30,000 programs that load, store and jump around both ends of the text buffer, 3.5~million steps with 641,230 such loads. There was no difference.
\section{The tests in more detail}\label{app:tests}

\subsection{The machine, chip by chip}\label{app:rules}

\paragraph{Functions, for every input.} On three chips, an NVIDIA L4, an AMD EPYC and an Intel Cascade Lake, we tried every line of Table~\ref{tab:rules} about a function at every number that it speaks about: 31{,}000 numbers of 16 bits for SiLU and as many for the sigmoid, 1.2 billion of 32 bits for the inverse root, 2.1 billion for the exponential, and 4.3 billion for the rounding to 16 bits. None failed. The greatest error of the inverse root was about a quarter of what the theorem allows. In the recorded runs below the eleven layers call these functions at few inputs, for example the inverse root at 7 and the SiLU of the units at fewer than 900, and each input always gave the same result.

\paragraph{Single operations.} In 4.5 billion additions, products and differences and 0.3 billion divisions of two 32-bit numbers, with many that lie in the middle between two results, the result was always the nearest number, and in the middle the even one. On one case every row that is written to the state depends (Appendix~\ref{app:rounding}): the new number minus the old one, plus the old one, must give the new one. For the new number 128 we tried all 193 million old numbers from $2^{-16}$ to 128, and for $2^{24}$ all 235 million from $1/16$ to $2^{24}$. Each of the three chips gave the new number every time.

\paragraph{Sums.} The sums of many products are another matter. Nobody can try them all, and special instructions compute them. Table~\ref{tab:processors} shows what the makers write about these instructions, or what was measured where they say too little. All nine chips can add as Table~\ref{tab:rules} says; on the ninth some versions of the library spoil it. On the L4 the results themselves show which unit adds. On the EPYC, the Cascade Lake and the Neoverse-V2 the library's log names its routine. Which instructions a routine uses, and what the library does on the other Intel and ARM chips, we took from its source and manual. For the A100 and the T4 it is a conclusion from the manual of their instructions, because the source of NVIDIA's matrix library is not public. Some instructions for 16-bit numbers read factors below $2^{-126}$ as 0. By the proven ranges the smallest factor other than 0 in a run is $2^{-117}$. In a chat with a call of 90 tokens or more some fall below $2^{-126}$, behind a norm. A chip that reads them as 0 computes as if the norm had given 0, which Table~\ref{tab:rules} allows below $2^{-126}$. The EPYC does this, the L4 does not, and both fit. In addition we searched for results that it forbids. For a row with two to five products a program goes through all orders of adding and all allowed roundings, and so finds every result that the assumption permits. In 18.4 million such rows on the three chips no other result came up. Longer rows have too many orders to try them all. In 3.1 million rows with six to nine products, one token at a time on the L4, each result was that of a simple order, rounded to the nearest number. Deliberately spoilt adders were caught.

\begin{table}[H]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}P{0.215\linewidth}P{0.275\linewidth}P{0.14\linewidth}P{0.135\linewidth}rr@{}}
\toprule
chip & what adds a row's products & each addition & known from & positions & wrong \\
\midrule
NVIDIA L4 & 32-bit multiply-adds & to nearest & \citep{nvidia2026ptx}, measured & 196{,}022 & 0 \\
NVIDIA A100 & the same, or a matrix unit & to nearest, or cut off & \citep{nvidia2026ptx,khattak2025tensor} & 12{,}983 & 0 \\
NVIDIA T4 & 32-bit multiply-adds & to nearest & \citep{nvidia2026ptx} & 12{,}983 & 0 \\
Intel Sapphire Rapids & 16-bit matrix or dot unit & to nearest & \citep{intel2026manual} & 3{,}011 & 0 \\
Intel Cascade Lake & 32-bit multiply-adds & to nearest & \citep{intel2026manual} & 488 & 0 \\
Intel Haswell & 32-bit multiply-adds & to nearest & \citep{intel2026manual} & 488 & 0 \\
AMD EPYC Genoa & dot products of 16-bit numbers & to nearest & measured & 5{,}024 & 0 \\
ARM Neoverse-N1 & 32-bit multiply-adds & to nearest & \citep{arm2026isa} & 488 & 0 \\
ARM Neoverse-V2 & dot products of 16-bit numbers; the library stores partial sums in 16 bits & to a neighbour, then to 16 bits & \citep{arm2026isa}, measured & 356 & 8{,}088 \\
\quad oneDNN switched off & products of 16-bit numbers in pairs & to a neighbour & source code & 488 & 0 \\
\quad PyTorch 2.12.0 & 32-bit multiply-adds & to nearest & source code & 488 & 0 \\
\quad PyTorch 2.16.0 & products of 16-bit numbers in pairs & to a neighbour & source code & 488 & 0 \\
\bottomrule
\end{tabular}
\caption{How nine kinds of chips add the products of a row when one token is computed at a time, with PyTorch 2.9.1 unless another version is named. The last columns are recorded programs on the published layers: the positions that were compared with the exact numbers, \nColumns{} numbers after each of the eleven layers at each position, and how many of these numbers were wrong. The instructions for 16-bit numbers add in 32 bits, too. On the ninth chip 7 of 8 programs went wrong, and four of the runs ended early.}
\label{tab:processors}
\end{table}

\paragraph{One more bit.} The first form of our assumption was wrong, and the L4 showed it. It said that every partial sum is a number with 24 bits. For the three products $1.5$, $1.5\cdot2^{-24}$ and $-1.5$ this leaves 0, 1.5, 2 and 4 times $2^{-24}$ as possible results. With one token in a pass the card gives one of them. With several it gives 1 times $2^{-24}$ when the three stand side by side: its matrix unit adds eight products at once and cuts them off one place further. The form in Table~\ref{tab:rules} speaks about single roundings instead and does not ask that their results have 24 bits; so it covers this unit too. That a whole row that this unit computes, in the bit-exact model of \citet{khattak2025tensor}, fits Table~\ref{tab:rules} is a theorem of its own, for rows whose products are 0 or at least $2^{-100}$ in size.

\paragraph{Every operation of a run.} The strongest test of the definition is a run of the model itself. A separate AI agent looked at everything that the published layers computed for two programs, on the L4 and on two x86 chips, one with dot products of 16-bit numbers and one without: each result of each operation, 8.4 billion numbers for the one program and 9.6 billion for the other. It computed every one of them again with exact numbers and compared it with its line in Table~\ref{tab:rules} and in the definition. None was outside. For every sum it found an order of adding, with allowed roundings, that gives exactly the machine's result. On the x86 chips the same held behind a tool call of 80 tokens, where squares of very small counters become 0. Six more programs on one of them, three behind tool calls of 60 to 80 tokens, gave another 53 billion results, and none was outside either. On the L4 the agent also took 24 tokens through all 43 layers, the scores and the choice at seven temperatures, 1.9 billion numbers, with the same result: none was outside, and every sum had such an order.

\paragraph{A setting that matters.} By default PyTorch allows an NVIDIA card to round partial sums to 16 bits (the setting \texttt{allow\_bf16\_reduced\_precision\_reduction}). Table~\ref{tab:rules} forbids this. The author's software switches it off, and so did our main runs. One token at a time, as in the theorem, we saw no forbidden sum with the default either, but the permission covers this case too, and nothing documented rules it out. With several tokens or several programs in one pass through the layers, which the theorem does not cover, the default gave forbidden sums on the L4 and the A100, on the L4 in 211{,}284 of 3.1 million rows with 64 and with 512 tokens, and in none of 1.5 million with 8; with the default switched off there were none. Extra runs with the default on the L4 showed no wrong number, 2{,}516 positions one token at a time and 25{,}966 with several tokens or programs in one pass; but no theorem protects them.

\paragraph{A library that does not add in 32 bits.} On an ARM chip of the type Neoverse-V2, with PyTorch 2.9.1 and without a graphics card, the product of a matrix with 16-bit numbers is computed in blocks, and the partial sum of a row goes from block to block as a 16-bit number. A row with the weights $256$, $1$, $-256$ in three different blocks and the inputs 1 gives 0 there, not 1. By its manual the library oneDNN, which computes these products, keeps partial sums in 32 bits unless it is asked for something else \citep{onednn2026accumulation}, and PyTorch does not ask. The published model meets such rows. The smallest program that we found has two instructions: \op{addi} writes 15 into $x_5$, and \op{mul} writes $x_5\cdot x_5$ into $x_7$. In the eighth layer one sum of this multiplication is $128\,(-33-224+32+225)=0$, and the ARM chip returns 128. The blocks explain it: after five of them the partial sum is $-257\cdot128$, which needs nine significant bits and becomes $-256\cdot128$ in 16 bits. So three units open that should stay closed, the last hexadecimal digit of the product becomes 2 instead of 1, and the model answers 226. The test of sums failed in the same way with PyTorch 2.6.0, 2.7.1, 2.8.0, 2.10.0 and 2.11.0. We ran the first 61 positions of eight recorded programs on version 2.9.1; seven went wrong within their first eleven tokens behind the start token. With oneDNN switched off, with matrix products in 32 bits whose results are rounded to 16, and with PyTorch 2.12.0 and 2.16.0 the eight programs ran without a difference. The cause lies in the Arm Compute Library, which oneDNN calls. Up to its version 52.6 it cut such products into blocks without a buffer in 32 bits; version 53 repairs this, and PyTorch has it from 2.14.0 on. PyTorch 2.12 and 2.13 take another routine for a single token, and are right there, but with two or more tokens in one pass they still add in this way. The theorem says nothing about the machine as it comes, and that is as it should be: the same file is right on one machine and wrong on another, and Table~\ref{tab:rules} tells the two apart. The search for forbidden results tells them apart as well. It found them in 2.0 of 9.2 million rows with two to five products on this chip, and in none after the switch or with PyTorch 2.16.0.

\subsection{Whole runs}

We also compared whole runs with the exact numbers. An interpreter computes the stored layers with whole numbers and powers of two, without any floating point. Beside it the published layers ran in the public implementation (transformers 5.27.1, one token at a time) on a graphics card (NVIDIA L4). The programs were our own: random programs of all instructions, programs that walk along the edges of the memories and of the number range, and ordinary ones such as sorting, prime numbers and the hash function SHA-256.

On \nPrograms{} programs with \nPositions{} positions, all \nColumns{} columns after each of the eleven layers were equal: \nCompared{} numbers, no difference. The next token was equal everywhere, too. The library's own text generation with random drawing wrote 4{,}889 tokens at temperature 60 and 2{,}469 at temperature 1 on an A100, all of them right. \nOpened{} of the \nUnits{} stored units opened at least once in these runs; for each of the other \nNeverOpen{} a program that bounds its gate shows that it can never open. So no unit and no head stayed untried, apart from units that can never open. Of 19 sign changes of single weights, 15 were noticed in one short run; the other four weights play no part in that run. A separate AI agent that had no part in the proof, with its own emulator, its own reader of the file and its own evaluator of the layers, computed all \nCompared{} numbers again and found no difference, nor in \nCheckerTokens{} further tokens of \nCheckerPrograms{} programs of its own. Before it saw our definition it had also written down every operation of the published layer code on its own; the two lists agree. While a program runs, the recurrent layers of the original model keep their states: \nOwnStates{} numbers compared, none changed.

\subsection{Whole chats}\label{app:chats}

We ran the author's chat program, unchanged, on an L4 and compared it with the exact numbers and with the official model.

\paragraph{The published calculator.} 25 questions, with long texts, several calls in one answer and expressions that are no numbers, led to 49 calls and 220,006 positions. All 324 million numbers behind the eleventh layer were the exact ones (the chat program computes the prompt twice, and both count), and so was every one of the 201,587 tokens that the processor had to choose. One answer reached the limit of 60,000 tokens of the processor, in its 16th call. With the option \texttt{-{}-slow}, which uses the library's own layers, we compared 1.6 billion numbers, behind each of the eleven layers at 106,370 positions of the answers to the same questions, three of them cut short, and none differed. Started from the command line, the author's program also runs an emulator beside the model and ends an answer where the two differ. It changes no token, and in our chats it never ended one. It can do so although the processor is right. After a run that ended in any other way than by the system call 93, it always does so at the next call, because the emulator begins that run at the instruction that stopped the last one, and the processor behind it. (The program shows the text when the answer has ended.) We asked 22 of the questions again with the calculator of standard instructions, the one that Section~\ref{sec:programs} covers: 232 million numbers, none different, and the same text in every chat, letter by letter. The processor needed 143,596 tokens for it instead of 74,667.

\paragraph{The chat program's copy of the layers.} By default the chat program cuts every matrix down to the block that holds its stored numbers, and leaves out heads without an output. A separate AI agent recorded everything that this copy computed on the L4 at 272 tokens of the processor, 5.0 billion results, and behind a call of 200 tokens, 1.1 billion, and computed every result again as in Appendix~\ref{app:rules}. None was outside Table~\ref{tab:rules}. At the words the numbers of the original columns enter. So it did the same at the words, closing tags, printed characters and new lines of eight recorded chats, 860 tokens of the text, also with the library's own code (on the L4 for two of them), and in both ways at the calls of 108 to 196 tokens of four more chats. These were 50 billion results on the L4 and 73 billion on an AMD EPYC, and none was outside. The 86 operations that PyTorch runs in a layer, and their order, are the same in this copy; the rows that it leaves out hold only zeros.

\paragraph{The chat against the official model.} The same agent recorded twelve chats, with the calculator of standard instructions and with the program that adds: 31 calls of up to 196 tokens, 126,417 tokens in all. It put them into the statement of Theorem~\ref{thm:chat}. The official model, executed in Lean along the tokens, made 104,122 steps and printed at every place the character that stood in the chat. The agent then changed the chats in 422 ways, for example one digit, a missing new line, or the answers of two calls exchanged. 414 of the changed chats do not satisfy the statement. The other eight do, and rightly. In five of them the program answers the changed call with the same error message as the original one. In three the agent had put 20,000 idle tokens in front of a character that the program prints only after more than 1,500 instructions; the statement allows 13 tokens for each of them.

\paragraph{Tokens and characters.} The theorems speak of tokens, and the user sees characters. For all 248,070 tokens with a text the rows of the file hold the first 16 bytes of what the tokenizer shows; the rows of 250 reserved tokens are empty. 6,881 tokens have more than 16 bytes. None of them loses a digit there. One loses plus signs, a row of 32 of them, which is no part of a plain sum, and the two special tokens \texttt{<|object\_ref\_start|>} and \texttt{<|object\_ref\_end|>} lose their last sign \texttt{>}. In a call with one of these two, or with a reserved token, the program may take another part of the text for the expression than a reader of the screen. Without such a token a plain sum on the screen, in a call of at most 80 tokens, is always the same sum for the program; 400,000 random calls, 123,069 of them plain sums on the screen, showed no other exception. The characters of the tag that opens a call can also be spelled by 192 sequences of ordinary tokens, for example \texttt{<}, \texttt{tool}, \texttt{\_call}, \texttt{>}, and those of the closing tag by 368. No run starts behind them. The marks around an answer are ordinary tokens for the processor, and the language model can write them too.

\paragraph{Sums.} With the program of Theorem~\ref{thm:sum} the model answered twenty questions with sums of up to 15 numbers and 39 digits, in 24 calls of up to 80 tokens. Every token of the processor was the right one, and so was every sum. Two chats show what the theorem covers and what not. Asked for the sum of twenty numbers, the model wrote a call of 120 tokens, more than the theorem covers, and read \texttt{error}. It then split the sum on its own into two calls of ten numbers and a third one for their results, and got it right. In the other chat the processor wrote 9999999999999999999999999999, 28 digits, which is right. The sentence of the language model behind it repeats the number with 25 digits. The theorem covers the first number and not the second.

\subsection{Reading many tokens at once}\label{app:kernel}

Software that computes many positions in one pass uses other routines than for one token at a time. This happens when a prompt is read, and it concerns the processor when a finished run stands in the prompt, as when a conversation is taken up again. With the implementation in the transformers library, 150,957 positions computed in this way showed no difference. With version 0.6.2 of flash-linear-attention, a library that speeds up these layers, the model chose another next token at \nChunkWrong{} of \nChunkPositions{} positions, when each program went through the layers in one pass. The cause is one factor, $1/\sqrt{128}$: within a block of 64 tokens this routine rounds the product with it to 16 bits, and between the blocks it stays in 32. When a register bit goes from 1 to 0 within a block, the two halves no longer cancel, and the bit reads as $1.06\cdot10^{-4}$ instead of 0. The smallest program that shows it starts with $x_5=1$, writes 2 into $x_5$ and copies it to $x_6$. With this one line changed back to its earlier form, all \nChunkPositions{} positions agree, and so does release 0.5.2, which the model's author used. Token by token, release 0.6.2 is right as well. The theorem of this paper is about computing token by token, as the author's software does.

\subsection{A search for errors over all values}\label{app:fault}

Before the proof was finished we searched the exact layers for wrong results with a SAT solver (CaDiCaL), over all values at once. For each of \nKinds{} kinds of instruction and each place of its record the question was: is there any content of the registers, any constant, any address and any memory word for which the model says another token than the specification asks for? Here the specification includes what the author documents as additions to the standard, such as the text buffer. There is none: the processor gives no wrong result. The theorem now says this for whole runs of covered programs. We tested the search by changing single places of the layers (the numbers are in the material), and this showed a gap in it: at first it had not compared the address that selects a memory row.

What the search did find is one missing fault. The word number of the program counter has 16 bits. After the last word of the code memory, at \texttt{0x7FFFC}, the processor goes on with the first word at \texttt{0x40000}, where the specification asks for an access fault. We confirmed it on the published model. No program that stays inside its code memory is affected, so no correct program is.

\subsection{The hash}\label{app:sha}

We wrote a program for the widely used hash function SHA-256, for messages of up to 55 bytes, in 136 instruction words. The message must be padded before, as the standard says. A proof in Lean says that the words then compute the function as its standard defines it \citep{nist2015sha}. A second theorem in Lean joins this with Theorem~\ref{thm:main} (Appendix~\ref{app:statements} prints it), and the same follows for the language model. Put the program into the code memory, the 72 constants of the standard into the read-only data and the message, padded as the standard says, at the start of the data memory, and give the start token. Then the last eight values that the model writes, in front of the record that ends the run, are the hash of the message. This holds for each of the more than $10^{132}$ messages; no test could say it. (For a program in C the same was proven by \citet{appel2015verification}.) The program takes 4{,}733 steps, and the model writes about 11{,}000 tokens for them. We also ran the published model, with all its 43 layers, on three messages: the empty one, one of 55 bytes, and \texttt{abc} with tokens drawn at random. It wrote 10{,}829, 11{,}427 and 11{,}011 tokens, each as the theorem says, and the three hashes were right. At every step the greatest score lay 16{,}384 above the next one, twice what the theorem promises. A separate AI agent ran eight messages with its own software for the start, one of them through all 43 layers and seven through the eleven added layers and the output head; all tokens and hashes were right.
\section{Computers in the weights of networks}\label{app:related}

Table~\ref{tab:related} compares computers and circuits in the weights of networks.

\begin{table}[H]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}P{0.23\linewidth}P{0.25\linewidth}P{0.19\linewidth}P{0.13\linewidth}P{0.12\linewidth}@{}}
\toprule
work & network & specification & arithmetic & means \\
\midrule
this paper & published language model, processor with \nWeights{} weights & official RISC-V model & 16 and 32 bits, any order of adding; exact & proof (Lean) \\
Norton \citep{norton2026universal} & made for the purpose, weights $-1$, 0, 1 & one-instruction computer & whole numbers & proof (Rocq) \\
Sun \citep{sun2026linear} & idealised linear attention & counter machine & exact fractions & proof (Lean) \\
Crick \citep{crick2026compilation,crick2026memory} & made for the purpose; one memory cell & own definitions & exact, 16 and 32 bits & proof (Lean) \\
Giannou et al.\ \citep{giannou2023looped} & made for the purpose & one-instruction computer & real numbers & paper \\
Percepta \citep{tzamos2026computers,percepta2026transformervm} & made for the purpose, 35 operations & WebAssembly & real numbers & argument, tests \\
Transformer-Oracle \citep{bialer2026oracle} & made for the purpose, 40 instructions & own definition & $\pm1$ & sketch, tests \\
Huang \citep{huang2026verified,huang2026grafting} & hand-written networks; circuits added to public models & own definitions & real numbers; 32 bits & proof (Lean), partly \\
Sah \citep{sah2026cpu} & arithmetic added to two public models & own definitions & 32 bits; 16 tested & paper, tests \\
Qwenputer and its successors \citep{agrawal2026qwenputermodel,agrawal2026chip8,fermion2026qwenlinux} & published language models & official test programs, own reference & 16 bits & tests \\
\bottomrule
\end{tabular}
\caption{Computers and circuits in the weights of networks, and how it is known that they are right.}
\label{tab:related}
\end{table}
\section{Mistakes on the way, and how they were found}\label{app:mistakes}

\begin{itemize}\setlength{\itemsep}{2pt}
\item \emph{An empty theorem.} The first version of the theorem on whole runs had a hypothesis that nothing could satisfy (Appendix~\ref{app:hypotheses}). Found while writing down the final statement. Since then every hypothesis has a theorem or a recorded run that meets it.
\item \emph{A second empty theorem.} The first form of the theorem on chats without a fault counted every token from a certain number on as a fault, the start token included. So it said nothing about any chat with a tool call. Found by the separate AI agent, which looked for a real chat that meets the conditions. Since then each closing theorem has a partner that shows that its hypotheses about the model and the run can hold, and a script refuses a state of the proof in which one is missing.
\item \emph{A chat that could stand still.} The theorem on the chat first allowed the processor to write tokens for ever while the official model took no step. Found by the same agent. The statement now counts: at most 13 tokens for each instruction.
\item \emph{Numbers that the definition left out.} At a word of the language model the norms of the code also add the word's own numbers in the 2,560 columns of the original model. The definition of the chat had 0 there, as at the tokens of the processor. So the theorem on the chat was about slightly other arithmetic than that of the code. No result changes by it, and so no comparison of results showed it. Found by an AI agent that read the paper as a referee, from the printed definitions. The theorem now allows any numbers up to $2^{16}$ in these columns.
\item \emph{A hypothesis that no tested run satisfied.} The first version of the theorem on whole runs also asked that two rows of the recurrent state hold a constant. The author's software leaves them empty until the first tool call. Found by the separate AI agent, which compared the hypothesis with real states, number by number.
\item \emph{A gap in the search for errors.} The search had compared the next token but not the address, the data and the return address that the memory heads take from the stream. Found by planting errors into the circuit: a wrong adder passed for loads. After the repair all instructions were searched again; no result changed.
\item \emph{Statements that said less than their words.} The first form of the final theorem had a condition on the length of the run that no recorded run met, and its clause on the end of a run would also have held for a processor that reports the wrong cause. Found by the separate AI agent, which put a real run into the statement.
\item \emph{A sentence ahead of its proof.} The text beside the final theorem said that the recurrent state holds the program counter bit for bit, but the statement left out the count of instructions since the last jump. Found by the separate AI agent. The statement now contains the count, with its small error.
\item \emph{Assumptions that were not true.} The first form of the assumption on sums excluded the matrix unit of NVIDIA's cards (Appendix~\ref{app:rules}). Found by asking a card the one question that decides. An earlier form assumed that no number ever leaves the range of the format, but the square of a very small counter does. Found while the proof of this assumption was planned. And it is assumed that a token with probability 0 is never drawn, which is not strictly true on CPUs; this assumption stays, and Table~\ref{tab:rules} says so. Found by the separate AI agent in the library's source, and then made to happen.
\item \emph{A build of two halves.} Once the printed list of axioms was right and the proof was not one: five compiled files had been made against an older translation of the official model. Lean's import did not notice; both kernels rejected the export. Since then a list of axioms counts only after a replay of the same files.
\item \emph{A wrong sentence about \op{fence.i}.} We had called this instruction illegal, because its module was missing in our translation. Found by running our text against the official emulator on random programs.
\item \emph{A false lemma.} The first statement about sums of digits allowed a value that breaks it. Found in the attempt to prove it.
\item \emph{Numbers.} The design text of the processor counts 1,040,595 weights, 99 heads and 42,012 units. They belong to a version without the text buffer. The published file has \nWeights, \nHeads{} and \nUnitsNamed. Found by counting.
\end{itemize}
\section{Material and versions}\label{app:material}

The data set (\href{https://doi.org/10.5281/zenodo.25851640}{doi:10.5281/zenodo.25851640}) has two archives. The first is the proof, one Lean project: the stored numbers as data, all definitions and proofs, the program that adds, with its commented listing, and the official RISC-V model in Lean with the script that makes it. One command builds everything from nothing, lets two kernels check the finished theorems from an empty environment, and prints the axioms. Two more compare the numbers that Lean holds with those of the published file. A short guide leads through the main definitions that stand under the theorems. The second archive holds what is behind the tests: the exact interpreter and the comparison with the running model, the tests of Table~\ref{tab:rules}, chip by chip, a command that tests the reader's own machine, the search over all values, the comparison of loaded states, the recorded chats, the calculator without the added instructions, the tests of the program that adds, the scripts that carry the numbers of the file into Lean, and the reports and programs of the separate AI agent that checked the work and had no part in the proof. The model file is not included; a script fetches it from its author's page and compares its checksums.

\paragraph{Model.} \texttt{huggingface.co/divagr1925/Qwen3.5-4B-Qwenputer}, revision \texttt{994df14}; the eight weight files are the same in the later revisions \texttt{5ba9ad0} and \texttt{b14ec56}. \paragraph{Code of the author.} \texttt{github.com/divagr18/qwenputer}, commit \texttt{0cab5703}. \paragraph{Official model.} \texttt{github.com/riscv/sail-riscv}, release 0.14.1, commit \texttt{e4b243f4}, translated by Sail 0.20.3. \paragraph{Proof assistant.} Lean 4.35.0-rc3 with Mathlib. \paragraph{Layer code.} transformers 5.27.1, PyTorch 2.9.1 unless another version is named.
\end{document}